\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Operators with finitely many invariant subspaces},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Rr}{\mathcal{R}}
\newcommand{\Mod}{\mathrm{Mod}}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\newcommand{\LatL}{\Lat_{\ast}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Operators with finitely many invariant subspaces}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
We consider bounded operators on Hilbert space that have only finitely many closed invariant subspaces. Such an operator determines the finite lattice of these subspaces, the dimension of each gap between adjacent invariant subspaces, which is one or infinite, an eigenvalue for each one-dimensional gap, and its spectrum. We determine all combinations of these data that occur. If the space is infinite-dimensional and the spectrum is connected, then the lattice, the gap dimensions and the eigenvalues are restricted only by four elementary conditions, and the spectrum can be any nonempty compact connected set that contains the eigenvalues. In particular, for every finite lattice with at least two elements and every nonempty compact connected subset of the plane there is an operator that has this lattice of invariant subspaces, this spectrum and only infinite-dimensional gaps. In general the spectrum has finitely many components, and the lattice is a product with one factor for each component. The proofs develop recent constructions of operators without nontrivial invariant subspaces and are given in full.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on a complex Hilbert space $\HH\ne0$, and let $\Lat T$ be the lattice of its closed invariant subspaces. This paper is about the operators for which $\Lat T$ is finite. If
$\dim\HH<\infty$, these are the cyclic operators, and $\Lat T$ is a product of chains, one for each eigenvalue \cite{BF67}. If $\dim\HH=\infty$ and $\Lat T$ is finite, then there are adjacent invariant subspaces
$N\subset N'$ with $\dim(N'\ominus N)=\infty$, and the compression of $T$ to $N'\ominus N$ has no nontrivial closed invariant subspace. So operators of this kind exist on infinite-dimensional spaces if and only if
the invariant subspace problem for Hilbert space has a negative answer. A recent preprint \cite{A5} gives a negative answer: it constructs an operator on $\ell^2$ that is \emph{transitive}, that is, has no nontrivial closed invariant subspace. We use ideas of this construction, but we do not use the result: Theorem~\ref{thmA}, applied to the lattice with two elements, gives such operators again, and our proof of Theorem~\ref{thmA} is complete. Liu and Guo \cite{LG26} developed the construction of \cite{A5} further and proved that every
finite lattice with at least two elements is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$.

Besides the lattice, an operator with finite $\Lat T$ determines the dimensions of the gaps between adjacent invariant subspaces, the eigenvalues that belong to the one-dimensional gaps, and its spectrum. We
determine all combinations of these data that occur.

\subsection*{Labelled lattices}
We write $x\lessdot x'$ if $x<x'$ are elements of a lattice with no element strictly between them, and we call $x\lessdot x'$ a \emph{cover}. If $N\lessdot N'$ is a cover in $\Lat T$, its \emph{gap} $N'\ominus N$ is one-dimensional or
infinite-dimensional (Lemma~\ref{lem:gaps}). If it is one-dimensional, then $(T-\mu)N'\subseteq N$ for exactly one $\mu\in\C$, the \emph{eigenvalue} of the gap.

A \emph{labelling} of a finite lattice $L$ is a map $t$ from the set of covers of $L$ to $\C\cup\{\infty\}$, and $(L,t)$ is called a \emph{labelled lattice}. A cover with label $\mu$ is a \emph{$\mu$-cover}; it is \emph{finite} if $\mu\in\C$. If $\Lat T$ is finite, we label the covers with
one-dimensional gaps by their eigenvalues and all others by $\infty$, and we write $\LatL T$ for this labelled lattice. Isomorphisms of labelled lattices are lattice isomorphisms that preserve the labels.

\begin{definition}\label{def:adm}
A labelling of a finite lattice $L$ is \emph{admissible} if the following conditions hold.
\begin{enumerate}[label=(L\arabic*)]
\item Every maximal chain of $L$ contains an $\infty$-cover.
\item Let $x\lessdot x'$ be a $\mu$-cover, $\mu\in\C$, and let $s\in L$. If $x\vee s\ne x'\vee s$, then $x\vee s\lessdot x'\vee s$ is a $\mu$-cover. If $x\wedge s\ne x'\wedge s$, then $x\wedge s\lessdot x'\wedge s$ is a $\mu$-cover.
\item For $\mu\in\C$ and $x\in L$ there is at most one $\mu$-cover $x\lessdot x'$ and at most one $\mu$-cover $x''\lessdot x$.
\item If $x\lessdot x'$ is a $\mu$-cover, $x'\lessdot x''$ is a $\nu$-cover, $\mu,\nu\in\C$ and $\mu\ne\nu$, then the interval $[x,x'']$ has exactly four elements.
\end{enumerate}
\end{definition}

If $\dim\HH=\infty$ and $\Lat T$ is finite, these conditions hold for $\LatL T$ for simple reasons (Proposition~\ref{prop:nec}). For example, two distinct $\mu$-covers $N\lessdot N_1$ and $N\lessdot N_2$ would give a two-dimensional quotient $(N_1+N_2)/N$ on which $T$ acts as the scalar $\mu$, and hence infinitely
many invariant subspaces. Condition (L2) holds because a one-dimensional gap stays one-dimensional, with the same eigenvalue, or disappears when one takes sums or intersections with a third invariant subspace, and (L4) because an operator on a two-dimensional space with two different eigenvalues has exactly four invariant subspaces. Our main result is that there are no other restrictions.

\begin{mainthm}[connected spectrum]\label{thmA}
Let $(L,t)$ be a finite labelled lattice and let $\Sigma\subset\C$ be nonempty, compact and connected. There is a bounded operator $T$ on $\ell^2$ with $\sigma(T)=\Sigma$ and $\LatL T\cong(L,t)$ if and only if $t$ is admissible and all finite labels of $t$ belong to $\Sigma$.
\end{mainthm}

By (L1) a lattice with an admissible labelling has at least two elements, and on such a lattice the labelling with the constant value $\infty$ is admissible. So every finite lattice with at least two elements occurs together with every nonempty compact connected set $\Sigma$, with infinite-dimensional gaps only. For $\Sigma=\{0\}$ this is the theorem of Liu and Guo. If $L$ has
two elements, Theorem~\ref{thmA} says that every such $\Sigma$ is the spectrum of an operator on $\ell^2$ without nontrivial closed invariant subspaces; this is also proved in \cite{CoolRmal} and, if $\Sigma$ is contained in the closed unit disc and does not contain the unit circle, in \cite{NK26}, where the operators are contractions.

If $\Lat T$ is finite, then $\sigma(T)$ has finitely many components, every $N\in\Lat T$ is the direct sum of its images under the corresponding Riesz projections, and $\Lat T$ is a product with one factor for each component. For labelled lattices $(L_1,t_1),\dots,(L_c,t_c)$ let $\prod_i(L_i,t_i)$ be the lattice $\prod_iL_i$ in which a cover that is given by $x_i\lessdot x_i'$ in the $i$-th coordinate, with fixed other coordinates, has the label $t_i(x_i\lessdot x_i')$.

\begin{mainthm}[arbitrary spectrum]\label{thmB}
Let $(L,t)$ be a finite labelled lattice and let $\Sigma\subset\C$ be nonempty and compact. There is a bounded operator $T$ on a Hilbert space with $\sigma(T)=\Sigma$ and $\LatL T\cong(L,t)$ if and only if $\Sigma$ has finitely many connected components $\Sigma_1,\dots,\Sigma_c$ and
$(L,t)\cong\prod_{i=1}^c(L_i,t_i)$, where for each $i$ one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item $t_i$ is admissible and all its finite labels belong to $\Sigma_i$;
\item $\Sigma_i=\{\omega_i\}$, and $L_i$ is a chain with at least two elements all of whose covers are $\omega_i$-covers.
\end{enumerate}
\end{mainthm}

The space of $T$ is then separable, and $T$ can be taken on $\ell^2$ if and only if (a) holds for at least one $i$. If (b) holds for all $i$, then $T$ is an operator on a finite-dimensional space, and Theorem~\ref{thmB} is the result of \cite{BF67}.

Admissible labellings can be described explicitly. They arise from finite lattices $M$, whose covers all have the label $\infty$, by replacing each element of $M$ by a product of chains with finite labels, one chain for each label. The order between these
products is given by integers that satisfy a simple composition rule. This is Theorem~\ref{thm:structure}.

\subsection*{Examples}
A chain with the labels $t_1,\dots,t_n$, from bottom to top, is the labelled lattice of an operator on $\ell^2$ if and only if at least one $t_j$ is $\infty$ and any two consecutive finite labels are equal. If $\Lat T$ is isomorphic to the lattice $M_k$ that consists of $k\ge3$ pairwise incomparable elements, a least and a greatest element, then all gaps are infinite-dimensional: if $0\lessdot a$ is a $\mu$-cover and $b,c$ are two other atoms, then by (L2) $b\lessdot1$ and $c\lessdot1$ are $\mu$-covers, contrary to (L3), and covers $a\lessdot1$ are treated in the same way. If one atom of $M_3$ is replaced by a two-element chain or by a product of two such chains, finite labels are possible; see Example~\ref{ex:M3}, and Example~\ref{ex:pentagon} for the pentagon.

For distributive lattices the conditions simplify. Let $P$ be a finite poset and $\cO(P)$ the lattice of its down-sets; by Birkhoff's theorem every finite distributive lattice is of this form. The covers of $\cO(P)$ are the pairs $S\lessdot S\cup\{p\}$ of down-sets with $p\notin S$.

\begin{corollary}\label{cor:posets}
Let $P$ be a finite poset. If $\cO(P)\cong\Lat T$ for a bounded operator $T$ on $\ell^2$, then the labels of $\LatL T$ have the form $t(S\lessdot S\cup\{p\})=\tau(p)$ with a map $\tau:P\to\C\cup\{\infty\}$. A map $\tau$ occurs in this way if and only if
\begin{enumerate}[label=(\roman*)]
\item $\tau(p)=\infty$ for some $p\in P$;
\item $\tau(p)\ne\tau(q)$ whenever $p,q$ are incomparable and $\tau(p),\tau(q)\in\C$;
\item $\tau(p)=\tau(q)$ whenever $p\lessdot q$ in $P$ and $\tau(p),\tau(q)\in\C$.
\end{enumerate}
\end{corollary}

Hence for a given set $\Xi\subseteq P$ there is an operator $T$ on $\ell^2$ with $\Lat T\cong\cO(P)$ whose one-dimensional gaps are those of the covers $S\lessdot S\cup\{p\}$ with $p\in\Xi$ if and only if $\Xi\ne P$ and every connected component of the graph on $\Xi$ whose edges are the pairs $p\lessdot q$ in $P$ with $p,q\in\Xi$ is a chain. The necessity follows from (i)--(iii); conversely one gives all elements of a component the same finite label and different components different labels. So the necessary condition in \cite[Proposition~8.5(i)]{Tom26} is sufficient. Together with Theorems~\ref{thmA} and~\ref{thmB} this answers \cite[Question~12.2]{Tom26} for finite lattices.

\subsection*{Earlier work}
For quasinilpotent operators, that is, for $\Sigma=\{0\}$, all finite labels are $0$, and Theorem~\ref{thmA} was proved in \cite[Theorem~B]{Tom26}. There the operators with infinite-dimensional gaps are constructed in two ways: for distributive lattices by coupling transitive operators that are built as in \cite{A5}, and for the other lattices by a modification of the construction in \cite{LG26}. Yuan and Ren \cite{YR26} realize every finite lattice with at least two elements, and
certain infinite lattices, by quasinilpotent operators, and Liu, Guo and Deng \cite{LG26b} realize the ideal lattices of countable join-semilattices with a least element and at least two elements on $\ell^p$, $1\le p<\infty$, and on $c_0$; in these papers all gaps are infinite-dimensional. Operators without nontrivial closed invariant subspaces and with prescribed spectrum
were constructed in \cite{CoolRmal} and \cite{NK26}. The first operators without nontrivial closed invariant subspaces, on Banach spaces, are due to Enflo \cite{Enf87} and Read \cite{Rea84}. Classical examples of lattices $\Lat T$ are collected in the chapter ``Examples of invariant subspace lattices'' of \cite{RR73}. New here are the treatment of several eigenvalues (Theorem~\ref{thm:structure}), the prescribed spectrum for all admissible labelled lattices (Theorem~\ref{thmA}) and the case of a disconnected spectrum (Theorem~\ref{thmB}).

In Sections~\ref{sec:base} and~\ref{sec:ranges} we say which ideas are taken from these papers. The proofs below are nevertheless complete: apart from standard facts of operator theory and lattice theory nothing is used without proof, in particular no result of the recent papers \cite{Bad26,A5,CoolRmal,LG26,LG26b,Mar26,NK26,Tom26,YR26}.

\subsection*{Outline}
Section~\ref{sec:nec} contains the necessary conditions and Section~\ref{sec:lattices} the description of the admissible labellings. The main step is Theorem~\ref{thm:base} in Section~\ref{sec:base}. For every finite lattice $M$ with at least two elements and every nonempty compact connected $\Sigma$ it gives an operator $T$ with $\sigma(T)=\Sigma$ and
an isomorphism $e\mapsto\HH_e$ of $M$ onto $\Lat T$ such that all gaps are infinite-dimensional and, in addition,
\[
\HH_c\not\subseteq(T-\lambda)\HH+\HH_d\qquad\text{whenever }c\not\le d\text{ and }\lambda\in\Sigma .
\]
This property makes it possible to insert one-dimensional gaps. Let $\lambda\in\Sigma$ and $r\ge1$, and let $\Rr\subseteq\HH$ be a Hilbert space, continuously included, with $(T-\lambda)^r\HH\subseteq\Rr$ and $T\Rr\subseteq\Rr$. A closed invariant subspace of $T|_{\Rr}$ whose closure in $\HH$ is $\HH_m$ lies between the closure of $(T-\lambda)^r\HH_m$ in $\Rr$ and
$\Rr\cap\HH_m$. In Section~\ref{sec:ranges} we choose $\Rr$ such that the quotients of these spaces are finite-dimensional and form a prescribed diagram of $\C[z]$-modules. In Section~\ref{sec:several} this is done at several points $\lambda$ simultaneously, which proves Theorem~\ref{thmA}. Theorem~\ref{thmB} is proved in Section~\ref{sec:spec}. For this we need in addition that, for a given operator $T'$ with $\sigma(T')\cap\Sigma=\emptyset$, the operator $T$ of Theorem~\ref{thm:base} can be chosen such that every closed invariant subspace of $T'\oplus T$ has the form $N'\oplus N$ with $N'\in\Lat T'$ and $N\in\Lat T$. We prove this if some closed disc of positive radius contains $\sigma(T')\cup\Sigma$ and has a point of $\Sigma$ on its boundary. Section~\ref{sec:open}
contains questions.

\subsection*{Conventions}
Operators are bounded and linear, and Hilbert spaces are complex. Elements of $\Lat T$ are closed subspaces; $N\vee K$ is the closure of $N+K$ and $N\wedge K=N\cap K$. If $\Rr$ is a Hilbert space that is contained in $\HH$ with another norm, then the elements of $\Lat(T|_{\Rr})$ are closed in the norm of $\Rr$. For $N\subseteq N'$ in $\Lat T$ the
\emph{compression} of $T$ to $N'\ominus N$ is the operator $x\mapsto PTx$ on this space, where $P$ is the orthogonal projection onto $N'\ominus N$; a closed subspace $K$ of $N'\ominus N$ is invariant under it if and only if $N\oplus K\in\Lat T$. Finite lattices have a least element $0$ and a greatest element $1$. The symbol $1$ also denotes identity operators, and $T-\mu$ stands for $T-\mu1$. Inner products are linear in the first variable. For a Hilbert space $E$ and $D\ge1$ let $E^D$ be the orthogonal sum of $D$ copies of $E$, and for an operator $G$ on $E$ let $G^{\oplus D}=G\oplus\dots\oplus G$ on $E^D$.

\section{Necessary conditions}\label{sec:nec}

\begin{lemma}\label{lem:gaps}
Let $N\lessdot N'$ be a cover in $\Lat T$. Then $N'\ominus N$ is separable, and its dimension is one or infinite. If it is one, there is exactly one $\mu\in\C$ with $(T-\mu)N'\subseteq N$.
\end{lemma}

\begin{proof}
The compression $\bar T$ of $T$ to $N'\ominus N\ne0$ has no nontrivial closed invariant subspace. So $N'\ominus N$ is the closed span of $x,\bar Tx,\bar T^2x,\dots$ for every $x\ne0$, and it is separable. If its dimension is finite, then $\bar T$ has an eigenvector, so the dimension is one and $\bar T$ is a scalar $\mu$.
\end{proof}

If $\Lat T$ is finite, $\zeta\notin\sigma(T)$ and $N\in\Lat T$, then
\begin{equation}\label{eq:res}
(T-\zeta)N=N .
\end{equation}
Indeed, the subspaces $(T-\zeta)^nN$, $n\ge0$, are closed, invariant and decreasing, so two consecutive ones are equal, and~\eqref{eq:res} follows because $T-\zeta$ is invertible.

\begin{proposition}\label{prop:nec}
Let $T$ be a bounded operator on an infinite-dimensional Hilbert space $\HH$ with finite $\Lat T$. Then $\HH$ is separable, the labelling of $\LatL T$ is admissible, and its finite labels belong to $\sigma(T)$.
\end{proposition}

\begin{proof}
Along a maximal chain of $\Lat T$ the gaps are pairwise orthogonal and span $\HH$. By Lemma~\ref{lem:gaps} $\HH$ is separable, and one of the gaps is infinite-dimensional; this is (L1).

Let $N\lessdot N'$ be a $\mu$-cover, $\mu\in\C$, let $N'=N+\C u$, and let $K\in\Lat T$. The sum of a closed subspace and a finite-dimensional one is closed, so $N'\vee K=(N\vee K)+\C u$, and $(T-\mu)u\in N$ implies $(T-\mu)(N'\vee K)\subseteq N\vee K$. The space $(N'\cap K)/(N\cap K)$ is
isomorphic to a subspace of $N'/N$, and $(T-\mu)(N'\cap K)\subseteq N\cap K$. This gives (L2).

Suppose that $N\lessdot N_1$ and $N\lessdot N_2$ are distinct $\mu$-covers and $N_j=N+\C u_j$. Then $N+\C(u_1+\alpha u_2)$ is a closed invariant subspace for every $\alpha\in\C$, and these spaces are pairwise different. If $N_1\lessdot N'$ and $N_2\lessdot N'$ are distinct $\mu$-covers, then $(T-\mu)N'\subseteq N_1\cap N_2$, and $N_1\cap N_2$ has
codimension two in $N'$; so all the infinitely many subspaces between $N_1\cap N_2$ and $N'$ are invariant. Both cases contradict the finiteness of $\Lat T$, and (L3) follows.

In the situation of (L4) let $N\lessdot N'\lessdot N''$ be the two covers. The compression of $T$ to the two-dimensional space $N''\ominus N$ has the distinct eigenvalues $\mu$ and $\nu$, so it has exactly four invariant subspaces.

Finally, let $N\lessdot N'$ be a $\mu$-cover, $\mu\in\C$. If $\mu\notin\sigma(T)$, then $(T-\mu)N'=N'$ by~\eqref{eq:res}, contrary to $(T-\mu)N'\subseteq N$.
\end{proof}

\begin{remark}\label{rem:hyper}
If $\Lat T$ is finite, then every $N\in\Lat T$ is invariant under every bounded operator $A$ that commutes with $T$, so Theorems~\ref{thmA} and~\ref{thmB} also describe the lattices of hyperinvariant subspaces of these operators. For $\zeta\in\C$ with $|\zeta|>\|A\|$ the space
$N_\zeta=(1-\zeta^{-1}A)N$ is a closed invariant subspace of $T$, and the orthogonal projection onto $N_\zeta$ converges in norm to the projection onto $N$ as $|\zeta|\to\infty$. Since $\Lat T$ is finite, $N_\zeta=N$ for large $|\zeta|$, and $AN\subseteq N$.
\end{remark}

\section{Admissible labellings}\label{sec:lattices}

\subsection{Gap data and modules}
A \emph{gap datum} on a finite lattice $M$ is a pair $(k,\kappa)$ of a function $k:M\to\{0,1,2,\dots\}$ and integers $\kappa(m,m')$ for $m<m'$ in $M$ such that
\begin{equation}\label{eq:gapdatum}
\begin{aligned}
&\max(0,k(m)-k(m'))\le\kappa(m,m')\le k(m)&&\text{for }m<m',\\
&\kappa(m,m'')=\min\bigl(k(m),\kappa(m,m')+\kappa(m',m'')\bigr)&&\text{for }m<m'<m'';
\end{aligned}
\end{equation}
we put $\kappa(m,m)=0$. Let $\Lambda\subset\C$ be finite and let $(k_\mu,\kappa_\mu)$, $\mu\in\Lambda$, be gap data on $M$. Let $L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})$ be the set of all pairs $(m,i)$ with $m\in M$ and $i=(i_\mu)_{\mu\in\Lambda}$, $0\le i_\mu\le k_\mu(m)$, ordered by
\[
(m,i)\le(m',j)\iff m\le m'\ \text{and}\ i_\mu-\kappa_\mu(m,m')\le j_\mu\ \text{for all }\mu\in\Lambda .
\]
If $i'$ arises from $i$ by replacing one coordinate $i_\mu$ by $i_\mu+1$, then $(m,i)\lessdot(m,i')$ gets the label $\mu$. All other covers get the label $\infty$.

It is useful to interpret this in terms of modules. Let $\Mod$ be the category of finite-dimensional $\C[z]$-modules, and regard $M$ as a category with one morphism $m\to m'$ for each pair $m\le m'$. For a functor $F:M\to\Mod$ let
\[
L(F)=\{(m,U):m\in M,\ U\text{ a submodule of }F(m)\},
\]
ordered by $(m,U)\le(m',U')$ if and only if $m\le m'$ and $F(m\to m')U\subseteq U'$.
Any two elements $(m,U),(m',U')$ of $L(F)$ have the join $(m\vee m',F(m\to m\vee m')U+F(m'\to m\vee m')U')$ and the meet $(m\wedge m',U'')$, where $U''$ is the set of all $v\in F(m\wedge m')$ that are mapped into $U$ and into $U'$. So $L(F)$ is a lattice. For gap data $(k_\mu,\kappa_\mu)$ on $M$ put
\begin{equation}\label{eq:F}
F(m)=\bigoplus_{\mu\in\Lambda}\C[z]/\bigl((z-\mu)^{k_\mu(m)}\bigr),\qquad F(m\to m')=\bigoplus_{\mu\in\Lambda}(z-\mu)^{e_\mu(m,m')},
\end{equation}
where $e_\mu(m,m')=k_\mu(m')-k_\mu(m)+\kappa_\mu(m,m')$. By~\eqref{eq:gapdatum} $e_\mu(m,m')\ge0$ and $k_\mu(m)+e_\mu(m,m')\ge k_\mu(m')$, so the maps are well defined. For $m<m'<m''$,
\[
e_\mu(m,m'')=\min\bigl(k_\mu(m''),\,e_\mu(m,m')+e_\mu(m',m'')\bigr),
\]
so $F$ is a functor. Every submodule of $F(m)$ is the direct sum of submodules of the modules $\C[z]/((z-\mu)^{k_\mu(m)})$, and these are determined by their dimensions $i_\mu\in\{0,\dots,k_\mu(m)\}$. The submodule of dimension $i_\mu$ is mapped by $(z-\mu)^{e_\mu(m,m')}$ onto the submodule of
$\C[z]/((z-\mu)^{k_\mu(m')})$ of dimension $\max(i_\mu-\kappa_\mu(m,m'),0)$. Hence
\begin{equation}\label{eq:LF}
L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})\cong L(F),
\end{equation}
where $(m,i)$ corresponds to $(m,U)$ if the $\mu$-primary part of $U$ has dimension $i_\mu$ for all $\mu$. In particular the left side is a lattice. We carry the labels over to $L(F)$. Then a cover $(m,U)\lessdot(m,U')$ has the label $\mu$ if and only if $z$ acts as $\mu$ on the one-dimensional module $U'/U$, and all other covers have the label $\infty$.

\begin{theorem}\label{thm:structure}
Let $(L,t)$ be a finite labelled lattice and $\Lambda$ the set of its finite labels. Then $t$ is admissible if and only if $(L,t)\cong L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})$ for gap data $(k_\mu,\kappa_\mu)$ on a finite lattice $M$ with at least two elements. In this case $M$ is isomorphic to the quotient of $L$ by the congruence generated by the finite
covers.
\end{theorem}

In $L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})$ two elements are identified by the congruence generated by the finite covers if and only if they have the same first coordinate. So $M$ is determined by $(L,t)$ up to isomorphism. For $\Lambda=\{0\}$ the theorem is contained in \cite[Theorem~9.1]{Tom26}.

\begin{proof}[Proof of ``if'']
We use the description by the functor $F$ in~\eqref{eq:F}. Since $M$ has at least two elements, (L1) holds. Let $(m,U)\lessdot(m,U')$ be a $\mu$-cover, $\mu\in\Lambda$, and let $(n,V)\in L(F)$. The joins of $(m,U)$ and $(m,U')$ with $(n,V)$ have the same first coordinate, and the quotient of their second coordinates is a quotient of $U'/U$. The
meets have the same first coordinate, and the quotient of their second coordinates is isomorphic to a submodule of $U'/U$. This gives (L2). If $U\subset F(m)$ had two distinct upper $\mu$-covers $U_1,U_2$, then $z$ would act as $\mu$ on the two-dimensional module $(U_1+U_2)/U$, which is impossible because the subquotients of
$\C[z]/((z-\mu)^k)$ have only one submodule of each dimension; lower covers are treated in the same way with $U/(U_1\cap U_2)$. This gives (L3). In the situation of (L4) the first coordinates of the three elements are equal, and $U''/U$ is a two-dimensional module on which $z$ has two different eigenvalues; it has four submodules.
\end{proof}

\subsection{Proof of ``only if''}
Let $t$ be an admissible labelling of $L$.

\emph{Step 1: the congruences $\theta_\mu$.} For $\mu\in\Lambda$ let $\theta_\mu$ be the equivalence relation on $L$ generated by the $\mu$-covers. By (L2) it is a congruence. In a class of $\theta_\mu$ every element has at most one upper and at most one lower $\mu$-cover, by (L3), and any two elements are connected by $\mu$-covers. So the class is a
sequence $x_0\lessdot x_1\lessdot\dots\lessdot x_k$ of $\mu$-covers. Classes of a congruence are intervals. Hence the class is the interval $[x_0,x_k]$, it is a chain, and all its covers are $\mu$-covers.

\emph{Step 2: independence.} Let $\mu\ne\nu$ in $\Lambda$. If the congruence $\theta_\mu\cap\theta_\nu$ were not trivial, it would identify the two elements of some cover, and this cover would be a $\mu$-cover and a $\nu$-cover. So
\begin{equation}\label{eq:indep}
\theta_\mu\cap\theta_\nu=0\qquad(\mu\ne\nu).
\end{equation}
We show that $\theta_\mu$ and $\theta_\nu$ permute, $\theta_\mu\circ\theta_\nu=\theta_\nu\circ\theta_\mu$. It is enough to find, whenever $a,b$ are the elements of a $\mu$-cover and $b,c$ those of a $\nu$-cover (in both covers $b$ may be the lower or the upper element), an element $d$ such that $a,d$ are the elements of a $\nu$-cover and $d,c$ those of a $\mu$-cover; the general case follows
by filling a rectangle with such squares. Let $a\lessdot b\lessdot c$, and let $d$ be the fourth element of $[a,c]$, see (L4). Then $d=a\vee d$ and $c=b\vee d$, so $d\lessdot c$ is a $\mu$-cover by (L2); and $a=b\wedge d$, $d=c\wedge d$, so $a\lessdot d$ is a $\nu$-cover. Let $b\lessdot a$ and $b\lessdot c$. Then $a\ne c$, and $d=a\vee c$ has the required properties by
(L2). The other two cases are dual.

Let $\theta$ be the join of all $\theta_\mu$, $\mu\in\Lambda$, and $\theta^\mu$ the join of all $\theta_\nu$ with $\nu\ne\mu$. Since the $\theta_\mu$ permute, these joins are the products of the relations in any order. The congruences of a lattice form a distributive lattice \cite{FN42}; so~\eqref{eq:indep} gives
\begin{equation}\label{eq:indep2}
\theta_\mu\cap\theta^\mu=0,\qquad\theta_\mu\circ\theta^\mu=\theta,\qquad\bigcap_{\mu\in\Lambda}\theta^\mu=0\ \text{ if }\Lambda\ne\emptyset .
\end{equation}
For the last equation let $|\Lambda|\ge2$. The intersection is the join of the congruences $\bigcap_\mu\theta_{f(\mu)}$ over all maps $f:\Lambda\to\Lambda$ with $f(\mu)\ne\mu$ for all $\mu$, and such an $f$ is not constant. If $\Lambda=\{\mu\}$, then $\theta^\mu=0$.

\emph{Step 3: finite covers.} A cover $x\lessdot x'$ of $L$ is finite if and only if $x\mathrel\theta x'$. Let $x\mathrel\theta x'$. Since $\theta$ is the product of the $\theta_\mu$, there are $x=z_0,z_1,\dots,z_n=x'$ such that each pair $(z_{l-1},z_l)$ belongs to some $\theta_\mu$. The elements $(z_l\vee x)\wedge x'$ have the same property, and they belong to $[x,x']=\{x,x'\}$. So $(x,x')$ belongs to some $\theta_\mu$, and $x\lessdot x'$ is a $\mu$-cover by Step~1. The converse is clear. In
particular $M=L/\theta$ has at least two elements, by (L1).

\emph{Step 4: the classes of $\theta$.} Let $m\in M$. The class $m$ is an interval $[0_m,1_m]$ of $L$. For $\mu\in\Lambda$ let $x_{\mu,0}\lessdot x_{\mu,1}\lessdot\dots\lessdot x_{\mu,k_\mu(m)}$ be the elements of the $\theta_\mu$-class of $0_m$, see Step~1. This class is contained in the class $m$, so $x_{\mu,0}=0_m$. We claim that
\begin{equation}\label{eq:prod}
i=(i_\mu)_\mu\longmapsto x(m,i):=\bigvee_{\mu\in\Lambda}x_{\mu,i_\mu}\qquad(0\le i_\mu\le k_\mu(m))
\end{equation}
is an isomorphism of a product of chains onto the class $m$, and that the covers $x(m,i)\lessdot x(m,i')$ with $i'_\mu=i_\mu+1$ and $i'_\nu=i_\nu$ for $\nu\ne\mu$ are $\mu$-covers. (If $\Lambda=\emptyset$, then $\theta=0$ and there is nothing to prove.) The element $x(m,i)$ belongs to the class $m$, and
\begin{equation}\label{eq:coord}
x(m,i)\mathrel{\theta^\mu}x_{\mu,i_\mu}\qquad(\mu\in\Lambda),
\end{equation}
since $x_{\nu,i_\nu}\mathrel{\theta_\nu}0_m$ for $\nu\ne\mu$. If $x(m,i)\le x(m,j)$, then $x_{\mu,i_\mu}\vee x_{\mu,j_\mu}\mathrel{\theta^\mu}x(m,i)\vee x(m,j)=x(m,j)\mathrel{\theta^\mu}x_{\mu,j_\mu}$. The elements $x_{\mu,i_\mu}\vee x_{\mu,j_\mu}$ and $x_{\mu,j_\mu}$ also belong to the same class of $\theta_\mu$, that of $0_m$; so they are equal because $\theta_\mu\cap\theta^\mu=0$, and $i_\mu\le j_\mu$. Hence~\eqref{eq:prod} is an order embedding. Let $x$ be an
element of the class $m$. Since $0_m\mathrel\theta x$ and $\theta=\theta_\mu\circ\theta^\mu$, for each $\mu$ there is $i_\mu$ with $0_m\mathrel{\theta_\mu}x_{\mu,i_\mu}\mathrel{\theta^\mu}x$. By~\eqref{eq:coord} $x(m,i)\mathrel{\theta^\mu}x$ for all $\mu$, so $x=x(m,i)$ by~\eqref{eq:indep2}. Thus~\eqref{eq:prod} is
an isomorphism. The covers in the class $m$ are those described in the claim, and by Step~3 each is a $\nu$-cover for some $\nu$. For $\mu\ne\nu$ we have $\theta_\nu\subseteq\theta^\mu$, so by~\eqref{eq:coord} and~\eqref{eq:indep2} a $\nu$-cover changes only the coordinate $i_\nu$.

\emph{Step 5: different classes.} Let $m<m'$ in $M$. Then $0_m\le0_{m'}$, because $0_m\wedge0_{m'}$ belongs to the class $m\wedge m'=m$. For $\mu\in\Lambda$ let $x_i=x_{\mu,i}$, $0\le i\le k_\mu(m)$, be the elements of Step~4 for $m$, and let $y_j$, $0\le j\le k_\mu(m')$, be those for $m'$. By (L2) the elements $x_i\vee0_{m'}$ and $x_{i+1}\vee0_{m'}$ are equal or form a $\mu$-cover. So
\[
x_i\vee0_{m'}=y_{\rho(i)}\quad\text{with}\quad\rho(0)=0,\quad\rho(i+1)-\rho(i)\in\{0,1\}.
\]
If $\rho(i+1)=\rho(i)+1$ and $i+2\le k_\mu(m)$, then $\rho(i+2)=\rho(i)+2$. Otherwise $x_{i+2}\le y'$, where $y=y_{\rho(i)}$ and $y'=y_{\rho(i)+1}$, while $x_{i+1}\not\le y$. By (L2), applied to $y\lessdot y'$ and $s=x_{i+2}$, $y\wedge x_{i+2}\lessdot y'\wedge x_{i+2}=x_{i+2}$ is a $\mu$-cover; these elements are different because $x_{i+2}\not\le y$. Since $x_{i+1}\lessdot x_{i+2}$ is also a
$\mu$-cover, (L3) gives $y\wedge x_{i+2}=x_{i+1}$ and $x_{i+1}\le y$, a contradiction. Hence
\[
\rho(i)=\max(i-\kappa_\mu(m,m'),0),\qquad\text{where }\kappa_\mu(m,m')=\max\{i:x_i\le0_{m'}\}.
\]
Clearly $0\le\kappa_\mu(m,m')\le k_\mu(m)$, and $k_\mu(m)-\kappa_\mu(m,m')\le k_\mu(m')$ since $\rho(k_\mu(m))\le k_\mu(m')$. If $m<m'<m''$, then $x_i\le0_{m''}$ if and only if $x_i\vee0_{m'}\le0_{m''}$, that is, if and only if $\rho(i)\le\kappa_\mu(m',m'')$, that is, $i\le\kappa_\mu(m,m')+\kappa_\mu(m',m'')$. So $(k_\mu,\kappa_\mu)$ is a gap datum on $M$.

\emph{Step 6: conclusion.} Let $x=x(m,i)$ and $y=x(m',j)$ in the notation of~\eqref{eq:prod}. If $x\le y$, then $m\le m'$. If $m=m'$, then $x\le y$ if and only if $i_\mu\le j_\mu$ for all $\mu$. If $m<m'$, then $x\le y$ if and only if $x\vee0_{m'}\le y$, and by Step~5
\[
x\vee0_{m'}=\bigvee_\mu(x_{\mu,i_\mu}\vee0_{m'})=x(m',i'),\qquad i'_\mu=\max(i_\mu-\kappa_\mu(m,m'),0).
\]
So $x\le y$ if and only if $i_\mu-\kappa_\mu(m,m')\le j_\mu$ for all $\mu$. Hence $x(m,i)\mapsto(m,i)$ is an isomorphism of $L$ onto $L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})$, and it preserves the labels by Steps~3 and~4. This completes the proof of Theorem~\ref{thm:structure}.\qed

\subsection{Examples}
\begin{proof}[Proof of Corollary~\ref{cor:posets}, given Theorem~\ref{thmA}]
If $\cO(P)\cong\Lat T$ for an operator $T$ on $\ell^2$, then the labelling of $\LatL T$ is admissible by Proposition~\ref{prop:nec}. Let $t$ be any admissible labelling of $\cO(P)$, let $p\in P$ and let $S\lessdot S\cup\{p\}$ and $S'\lessdot S'\cup\{p\}$ be covers. Then $S\cup S'$ does not contain $p$. If the first cover is a $\mu$-cover, $\mu\in\C$, then so is $S\cup S'\lessdot S\cup S'\cup\{p\}$ by (L2) with $s=S'$, and then also $S'\lessdot S'\cup\{p\}$ by (L2) with $s=S'\cup\{p\}$. Hence the
label depends only on $p$; call it $\tau(p)$. Now (i) is (L1). If $p,q$ are incomparable, let $S$ be the set of all $r\in P$ with $r<p$ or $r<q$. Then $S\lessdot S\cup\{p\}$ and $S\lessdot S\cup\{q\}$ are covers, and (L3) gives (ii). If $p\lessdot q$ in $P$, let $S$ be the set of all $r<q$ with $r\ne p$. Then $S\lessdot S\cup\{p\}\lessdot S\cup\{p,q\}$, and the interval between the first and
the last of these down-sets has only three elements; so (L4) gives (iii).

Conversely, let $\tau$ satisfy (i)--(iii). The labelling $t(S\lessdot S\cup\{p\})=\tau(p)$ satisfies (L1) by (i). If joining or meeting $S$ and $S\cup\{p\}$ with a down-set gives different elements, they differ by $p$, so (L2) holds. Two distinct upper or lower covers of a down-set belong to incomparable elements of $P$, so (ii) gives (L3). Let
$S\lessdot S\cup\{p\}\lessdot S\cup\{p,q\}$ be finite covers with different labels. If $p<q$, then every $r$ with $p<r<q$ would belong to $S\cup\{p\}$ and hence to $S$, and then $p\in S$; so $p\lessdot q$, contrary to (iii). Thus $p\not<q$, $S\cup\{q\}$ is a down-set, and the interval has four elements. This is (L4). So $t$ is admissible, and Theorem~\ref{thmA}, applied to a connected
compact set that contains the finite values of $\tau$, gives the operator.
\end{proof}

\begin{example}\label{ex:M3}
Let $M=M_3$ be the lattice with three atoms $a,b,c$. First let $\Lambda=\{\mu\}$. If $k_\mu(a)=1$ and $k_\mu=0$ otherwise, then $\kappa_\mu(a,1)=1$, and $L(M;k_\mu,\kappa_\mu)$ is $M_3$ with the atom $a$ replaced by a $\mu$-cover $a_0\lessdot a_1$. The other covers have the label $\infty$. Now let $\Lambda=\{\mu,\nu\}$ with $\mu\ne\nu$. If $k_\mu(a)=k_\nu(a)=1$ and all other values are $0$, then $a$ is
replaced by the four-element lattice $2^2$, whose covers have the labels $\mu$ and $\nu$.
\end{example}

\begin{example}\label{ex:pentagon}
For $n\ge1$ let $L$ consist of $0$, $1$, an element $b$ and a chain $a_0\lessdot a_1\lessdot\dots\lessdot a_n$ of elements that are incomparable to $b$; for $n=1$ this is the pentagon. A labelling of $L$ is admissible if and only if the covers that involve $0$, $1$ or $b$ are $\infty$-covers and any two consecutive
finite labels in the chain are equal. For instance, if $0\lessdot a_0$ were a $\mu$-cover, $\mu\in\C$, then so would be $b\lessdot1$, by (L2) with $s=b$, and then the pair $0<a_1$ would be a $\mu$-cover, by (L2) with $s=a_1$; but $0<a_0<a_1$. The labelling in which all covers $a_{j-1}\lessdot a_j$ have the label $\mu$ is obtained from $M=2^2$ with $k_\mu(a)=n$ at one atom $a$ and $k_\mu=0$ otherwise.
\end{example}

\section{Operators with infinite-dimensional gaps}\label{sec:base}

\subsection{Statement}
In this section we prove the following theorem. The operator $T'$ in it is needed only in Section~\ref{sec:spec}; for the proof of Theorem~\ref{thmA} we take $\HH'=0$. Then $\sigma(T')=\emptyset$, suitable $z_0$ and $a$ exist for every $\Sigma$ (take any $z_0$ with $\Sigma\ne\{z_0\}$), and~\eqref{eq:split-sum} says that $\Lat T=\{\HH_e:e\in M\}$.

\begin{theorem}\label{thm:base}
Let $M$ be a finite lattice with at least two elements and let $\Sigma\subset\C$ be nonempty, compact and connected. Let $T'$ be a bounded operator on a Hilbert space $\HH'$ with $\sigma(T')\cap\Sigma=\emptyset$, and suppose that there are $z_0\in\C$ and $a\in\Sigma$ with
$|a-z_0|=\max\{|z-z_0|:z\in\Sigma\cup\sigma(T')\}>0$. Then there are an operator $T$ on $\HH=\ell^2$ with $\sigma(T)=\Sigma$ and an isomorphism $e\mapsto\HH_e$ of $M$ onto $\Lat T$ such that all gaps are infinite-dimensional,
\begin{equation}\label{eq:gp}
\HH_c\not\subseteq(T-\lambda)\HH+\HH_d\qquad\text{whenever }c\not\le d\text{ in }M\text{ and }\lambda\in\Sigma ,
\end{equation}
and
\begin{equation}\label{eq:split-sum}
\Lat(T'\oplus T)=\{N'\oplus\HH_e:N'\in\Lat T',\ e\in M\}.
\end{equation}
\end{theorem}

The condition on $z_0$ and $a$ says that the closed disc with centre $z_0$ and radius $|a-z_0|$ contains $\Sigma\cup\sigma(T')$ and has the point $a$ of $\Sigma$ on its boundary. It is used only for~\eqref{eq:peak}, that is, to find an entire function whose modulus on $\Sigma\cup\sigma(T')$ has a strict maximum at $a$. In Section~\ref{sec:ranges} we express~\eqref{eq:gp} by saying that $T-\lambda$ is \emph{in general position} for every $\lambda\in\Sigma$.

The construction follows Liu and Guo \cite{LG26}, who constructed quasinilpotent operators with $\Lat T\cong M$ and infinite-dimensional gaps by developing the method of \cite{A5}, for which see also \cite{Bad26}. We write $T$ as a limit of finite-dimensional models. A model consists of one nilpotent block for each $i\in M\setminus\{0\}$, and the blocks are far from being orthogonal to each other; $\HH_e$ is the closure of
the span of the blocks with $i\le e$ of all models. The notion of a model, Lemma~\ref{lem:chain}, Proposition~\ref{prop:lift}, the test step and the graph step in Subsection~\ref{ss:ext}, Lemma~\ref{lem:detect}, the recursion in Subsection~\ref{ss:rec} and the arguments in Subsections~\ref{ss:prescribed} and~\ref{ss:excl} follow \cite[Sections~2--9]{LG26} closely. To obtain a prescribed spectrum we add normal blocks with spectrum in $\Sigma$ and
use polynomials that are small on $\Sigma$, as in \cite{NK26}; Lemmas~\ref{lem:small} and~\ref{lem:nil} and the computation of the spectrum correspond to \cite[Lemmas~4.1 and~3.3, Section~6]{NK26}. The normal blocks are also the reason for~\eqref{eq:gp}. New in comparison with \cite{LG26} and \cite{NK26} are the combination of the two constructions, the property~\eqref{eq:gp} (for quasinilpotent operators see \cite[Lemma~9.7]{Tom26}) and the operator $T'$ in~\eqref{eq:split-sum}.

The idea is as follows. The next model $E_{k+1}$ contains many copies of the present model $E_k$, and $E_k$ is embedded into $E_{k+1}$ by means of the first and the last copy. The operator $S_{k+1}$ is close to the orthogonal sum of copies of $S_k$ and a normal operator with spectrum in $\Sigma$, but one of its powers distinguishes the copies (Lemma~\ref{lem:chain}). So there are polynomials in $S_{k+1}$ that act on the first and on the last copy, and
there on the different blocks, like prescribed polynomials in the blocks of $S_k$ (Proposition~\ref{prop:lift}). This makes it possible to carry a lower bound for $\operatorname{Re}\ip{Ux}y$, where $U$ acts on each block as a polynomial in $S_k$, from one model to all later ones and to polynomials in the limit $T$. If $x$ belongs to an invariant subspace of $T$ and $y$ to its orthogonal complement,
such a bound is impossible. The recursion uses three kinds of steps in turn. A test step provides the lower bound (Lemma~\ref{lem:detect}). A graph step enlarges the blocks such that every vector of the block $i$ is close to the sum of a vector of the block $b$ and a vector of the block $c$ whenever $i\le b\vee c$; in the limit this gives $\HH_{b\vee c}=\HH_b\vee\HH_c$, while the operators $\Pi_e$ in~\eqref{eq:retr} show that the spaces $\HH_e$ do not become too large. A normal step adds to every block approximate eigenvectors for finitely many points of $\Sigma$; in the limit this gives $\Sigma\subseteq\sigma(T)$ and~\eqref{eq:gp}.

\subsection{Preparations}\label{ss:prep}
If the theorem holds for $\Sigma$ and $T'$, then it holds for $\alpha\Sigma+\beta$ and $\alpha T'+\beta$, $\alpha,\beta\in\C$, $\alpha\ne0$, with $\alpha T+\beta$ in place of $T$. So we may assume that $a=0$ and $\Sigma\subseteq\{|z|\le1/8\}$. Then $z_0\ne0$ and $|z-z_0|\le|z_0|$, that is, $2\operatorname{Re}(\bar z_0z)\ge|z|^2$, for $z\in\Sigma\cup\sigma(T')$. Hence the
entire function $h(z)=\exp(-\bar z_0z)$ satisfies
\begin{equation}\label{eq:peak}
h(0)=1,\qquad |h(z)|<1\quad(z\in(\Sigma\cup\sigma(T'))\setminus\{0\}).
\end{equation}

For a polynomial $q(z)=\sum_jc_jz^j$ let $|q|_1=\sum_jj|c_j|$. Telescoping the powers gives
\begin{equation}\label{eq:price}
\|q(X)-q(Y)\|\le|q|_1\|X-Y\|\qquad(\|X\|,\|Y\|\le1).
\end{equation}

\begin{lemma}\label{lem:small}
Let $\mathcal P$ be a bounded subset of a finite-dimensional space of polynomials $p$ with $p(0)=0$, let $n\ge1$ and $\varepsilon>0$. There is a constant $C$ such that for every $p\in\mathcal P$ there is a polynomial $\tilde p$ with
$\tilde p\equiv p\pmod{z^n}$, $\sup_\Sigma|\tilde p|\le\varepsilon$, $\|\tilde p(T')\|\le\varepsilon$ and $|\tilde p|_1\le C$.
\end{lemma}

\begin{proof}
It suffices to find, for each $e\ge1$ and $\varepsilon'>0$, a polynomial $s_e\equiv z^e\pmod{z^n}$ with $\sup_\Sigma|s_e|\le\varepsilon'$ and $\|s_e(T')\|\le\varepsilon'$, and then to take linear combinations. For $e\ge n$ take $s_e=0$. Let $e<n$ and $H_j=1-(1-h^j)^n$. Since $1-h^j$ vanishes at $0$, $H_j\equiv1\pmod{z^n}$.
On $\Sigma$ we have $|H_j|\le1+2^n$. Given $\eta\in(0,1)$, $|z^eH_j|\le(1+2^n)\eta$ on $\Sigma\cap\{|z|\le\eta\}$, and $|h|\le\vartheta<1$ on $\Sigma\cap\{|z|\ge\eta\}$ by compactness, so $|H_j|\le(1+\vartheta^j)^n-1\to0$ there. So $\sup_\Sigma|z^eH_j|\to0$ as $j\to\infty$. Since $0\notin\sigma(T')$,~\eqref{eq:peak} shows that the spectral radius of $h(T')$ is less than $1$, so
$(T')^eH_j(T')=(T')^e\bigl(1-(1-h(T')^j)^n\bigr)\to0$ in norm. Fix $j$ such that both quantities are at most $\varepsilon'/2$. The Taylor polynomials of degree at least $n$ of the entire function $z^eH_j$ are congruent to $z^e$ modulo $z^n$; they converge to $z^eH_j$ uniformly on $\Sigma$, and their values at $T'$ converge in norm to $(T')^eH_j(T')$. So one of them can be taken as $s_e$.
\end{proof}

\begin{lemma}\label{lem:nil}
For every finite $Z\subseteq\Sigma$ and $\varepsilon>0$ there are a normal operator $N_0$ and a nilpotent operator $V_0$ on a finite-dimensional Hilbert space with $\|V_0-N_0\|<\varepsilon$ and $Z\subseteq\sigma(N_0)\subseteq\Sigma$.
\end{lemma}

This is a finite-dimensional version of the fact that a normal operator whose spectrum is connected and contains $0$ is a norm limit of nilpotent operators \cite{Her74}.

\begin{proof}
\emph{Step 1.} For every $\eta\in(0,1)$ there are $n$, a nilpotent $V$ and a self-adjoint $H$ on $\C^n$ with $\|V-H\|\le\eta$ and $\sigma(H)\subseteq[-\eta,1]$ such that every point of $[0,1]$ has distance at most $\eta$ from $\sigma(H)$. For $0<r<1$ let $l=\log\frac1{1-r}$ and
\[
g(z)=-\tfrac1l\log(1-rz)=\tfrac1l\sum_{k\ge1}\tfrac{r^k}kz^k .
\]
For $|z|=1$ we have $-\frac1l\log(1+r)\le\operatorname{Re}g(z)\le1$, with equality on the left at $z=-1$ and on the right at $z=1$, and $|\operatorname{Im}g(z)|\le\frac\pi{2l}$, because $1-rz$ lies in the right half-plane. Fix $r$ with $\frac{\pi}{2l}\le\eta$; then also $\frac1l\log(1+r)<\frac{\log2}l<\eta$. For a continuous $\varphi$ on the unit circle let $T_n(\varphi)$ be the compression of multiplication by $\varphi$ to
$\spn\{1,z,\dots,z^{n-1}\}\subset L^2$. Then $V=T_n(g)=g(T_n(z))$ is nilpotent since $g(0)=0$, $H=T_n(\operatorname{Re}g)$ is self-adjoint with $\sigma(H)\subseteq[-\eta,1]$, and $\|V-H\|=\|T_n(\operatorname{Im}g)\|\le\eta$. Write $\varphi=\operatorname{Re}g=\sum_kc_kz^k$; the series converges absolutely. For $|\zeta|=1$
and $u=n^{-1/2}\sum_{j<n}\zeta^jz^j$ the $i$-th coefficient of $T_n(\varphi)u-\varphi(\bar\zeta)u$ is $-n^{-1/2}\zeta^i\sum_{i-k\notin[0,n)}c_k\zeta^{-k}$, so
\[
\|T_n(\varphi)u-\varphi(\bar\zeta)u\|^2\le\frac1n\sum_{i=0}^{n-1}\Bigl(\sum_{k>i}|c_k|+\sum_{k>n-1-i}|c_{-k}|\Bigr)^2\longrightarrow0\qquad(n\to\infty)
\]
uniformly in $\zeta$. Since $H$ is self-adjoint and $\varphi$ takes all values in $[0,1]$ on the circle, the last claim holds for large $n$.

\emph{Step 2.} The union $\Omega$ of the open discs of radius $\varepsilon/16$ about the points of $\Sigma$ is open and connected, so there is a continuous $\gamma:[0,1]\to\Omega$ with $\gamma(0)=0$ that passes through all points of $Z=\{\zeta_1,\dots,\zeta_q\}$, $\gamma(s_j)=\zeta_j$. Put $\gamma=0$ on $[-1,0]$ and choose a
polynomial $p$ with $p(0)=0$ and $|p-\gamma|\le\varepsilon/16$ on $[-1,1]$. Let $V,H$ be as in Step~1 with $\eta$ so small that $\|p(V)-p(H)\|<\varepsilon/4$ and $|p(s)-p(s')|\le\varepsilon/16$ for $s,s'\in[-1,1]$, $|s-s'|\le\eta$. Then $p(V)$ is nilpotent, $p(H)$ is normal, and its eigenvalues have distance at most $\varepsilon/8$ from
$\Sigma$. For each $j$ there is an eigenvalue $s$ of $H$ with $|s-s_j|\le\eta$, so $|p(s)-\zeta_j|\le\varepsilon/8$. On the orthogonal sum of $q$ copies (of one copy, if $Z=\emptyset$) let $V_0=p(V)\oplus\dots\oplus p(V)$, and let $N_0$ be obtained from $p(H)\oplus\dots\oplus p(H)$ by replacing, for an orthonormal basis of eigenvectors, one
eigenvalue in the $j$-th copy by $\zeta_j$ and all others by nearest points of $\Sigma$. Then $\|V_0-N_0\|<\varepsilon/4+\varepsilon/8$.
\end{proof}

A nilpotent operator $A$ on a $d$-dimensional space, $d\ge1$, is cyclic if and only if $A^{d-1}\ne0$; then there is $b$ such that $b,Ab,\dots,A^{d-1}b$ is a basis. Every nilpotent operator on a finite-dimensional Hilbert space is a limit of cyclic nilpotent operators: in an orthonormal basis in which it is strictly triangular, replace the zeros next to the diagonal by small nonzero numbers.

\begin{lemma}\label{lem:chain}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $d$, let $B\ge1$, $\tau>0$, $\|A\|+\tau<1$, and let $u,v\in\C$ with $|u|,|v|\le1$. For all sufficiently large $D$ there is an operator $Y$ on $F^D$ such that for all sufficiently small $\varsigma>0$ there is a cyclic nilpotent operator $W$ on $F^D$ with
\[
W^d=\varsigma Y,\qquad\|W-X\|<\tau,\qquad\|Y\|\le\|A\|+\tau,\qquad\|Y-Z\|\le2\tau,
\]
where $X=A^{\oplus D}$ and $Z=\diag(uA,0,\dots,0,vA)$. Moreover, if $dD\ge2d^2+B$ and the first component $\xi_0$ of $\xi\in F^D$ is not $0$, then every vector $(0,\dots,0,x)$, $x\in F$, is of the form $q(W)\xi$ with $q\in z^B\C[z]$.
\end{lemma}

\begin{proof}
There are $D_0$ and, for every $D\ge D_0$, numbers $a_0=u$, $a_{D-1}=v$ and $|a_j|\le\tau$ for $0<j<D-1$ with
\begin{equation}\label{eq:cancel}
\prod_{j=0}^{D-1}(1-a_jz)\equiv1\pmod{z^d}.
\end{equation}
Indeed, start with $(1-uz)(1-vz)$. If a product $Q$ of such factors has the form $1+cz^k+O(z^{k+1})$, $k\ge1$, choose an integer $m>|c|/\tau^k$ and multiply $Q$ by $(1-\frac cmz^k)^m=1-cz^k+O(z^{k+1})$; the factors $1-\frac cmz^k$ are products of the $k$ factors $1-\alpha z$, $\alpha^k=c/m$, and $|\alpha|<\tau$. After the steps $k=1,\dots,d-1$, add factors with
$a_j=0$.

Let $(Y\xi)_j=a_jA\xi_j+\tau\xi_{j-1}$ with $\xi_{-1}=0$. Then $Y$ commutes with $X$, and the bounds for $\|Y\|$ and $\|Y-Z\|$ are clear. The operator $Y-a_jX$ maps vectors with $\xi_0=\dots=\xi_{j-1}=0$ to vectors with $\xi_0=\dots=\xi_j=0$. Hence $\prod_j(Y-a_jX)=0$. Expanding the product, the coefficient of $X^kY^{D-k}$ is the coefficient of $z^k$ in \eqref{eq:cancel}, and
$X^d=0$; so $Y^D=0$.

Let $b$ be cyclic for $A$ and $e_{rs}=X^rY^s(b,0,\dots,0)$ for $0\le r<d$, $0\le s<D$. The component of $e_{rs}$ with index $s$ is $\tau^sA^rb$ and those with larger index vanish, so the $e_{rs}$ form a basis. Let $We_{rs}=e_{r+1,s}$ for $r<d-1$ and $We_{d-1,s}=\varsigma e_{0,s+1}$, with $e_{0,D}=0$. Then $W$ is nilpotent and cyclic, $W^de_{rs}=\varsigma e_{r,s+1}=\varsigma Ye_{rs}$ (for
$s=D-1$ both sides are $0$), and $W\to X$ as $\varsigma\to0$, because $Xe_{d-1,s}=0$.

For the last claim, note that $W^{d^2}=\varsigma^dY^d$. The first component of $Y^d\xi$ is $(uA)^d\xi_0=0$, and $Y^d(0,\dots,0,x)=(0,\dots,0,(vA)^dx)=0$. So $\xi\notin\ran W^{d^2}$ if $\xi_0\ne0$, and $(0,\dots,0,x)\in\ker W^{d^2}$. Let $f$ be a cyclic vector of $W$. Since $W$ is nilpotent, $\xi=W^jg(W)f$ with $j<d^2$ and a polynomial $g$ with $g(0)\ne0$. As $g(W)$ is invertible
with inverse in $\C[W]$, $\{q(W)\xi:q\in z^B\C[z]\}=\ran W^{j+B}\supseteq\ran W^{dD-d^2}=\ker W^{d^2}$, because $j+B\le dD-d^2$.
\end{proof}

\subsection{Models}\label{ss:models}
Let $I=M\setminus\{0\}$ and $B=2|I|$. A \emph{model} consists of a finite-dimensional Hilbert space $E$, a decomposition $E=\dot\sum_{i\in I}A_i$ into a direct sum of subspaces of the same dimension $d>B$, which need not be orthogonal, and an operator $S$ on $E$ with $\|S\|<1$ and $SA_i\subseteq A_i$ such that every $T_i=S|_{A_i}$ is nilpotent and cyclic. For $e\in M$ let $E[e]=\sum_{i\le e}A_i$; so
$E[0]=0$ and $E[1]=E$. Let
\[
\mathcal W(E)=\{U\in\mathcal B(E):\|U\|\le1,\text{ and for each }i\in I\text{ there is }q_i\in z^B\C[z]\text{ with }U|_{A_i}=q_i(T_i)\}.
\]
The notations $E[e]$ and $\mathcal W(E)$ suppress the subspaces $A_i$ and the operator $S$. One can take $q_i=\sum_{l=B}^{d-1}t_{l}z^l$, and the coefficients that occur for $U\in\mathcal W(E)$ are bounded, since $\mathcal W(E)$ is bounded and $T_i^B,\dots,T_i^{d-1}$ are linearly independent.

Let $D\ge2$ and let $R$ be a finite-dimensional Hilbert space, possibly $0$. We write the elements of $E'=E^D\oplus R$ as $x=(x_0,\dots,x_{D-1};x_R)$ and put
\begin{gather*}
J:E\to E',\quad Jx=2^{-1/2}(x,0,\dots,0,x;0),\qquad\Delta(U,V)=\diag(U,0,\dots,0,V)\oplus0_R\in\mathcal B(E'),\\
L_\pm:E'\to E,\quad L_-x=\sqrt2\,x_0,\quad L_+x=\sqrt2\,x_{D-1}.
\end{gather*}
$J$ is an isometry, $L_\pm J=1$, and for $x,y\in E'$
\begin{gather}
\|L_-x\|^2+\|L_+x\|^2\le2\|x\|^2,\label{eq:energy}\\
\ip{\Delta(U,V)x}y=\tfrac12\bigl(\ip{UL_-x}{L_-y}+\ip{VL_+x}{L_+y}\bigr).\label{eq:average}
\end{gather}

\begin{proposition}\label{prop:lift}
Let a model $(E;(A_i);S)$ and $\gamma,\delta,\varepsilon>0$ be given. There are $D\ge2$ with $dD\ge2d^2+B$, a model $(E^D;(A_i^D);W)$ with $\|W-S^{\oplus D}\|<\gamma$ whose blocks $W|_{A_i^D}$ are as in Lemma~\ref{lem:chain} with $A=T_i$, and numbers $\theta>0$ and $C$ such that the following holds. Let $R$ be a finite-dimensional Hilbert space, $N$ a normal operator on $R$ with
$\sigma(N)\subseteq\Sigma$, and let $S'$ be the operator of a model on $E'=E^D\oplus R$ with $\|S'-W\oplus N\|<\theta$. Then for all $U,V\in\mathcal W(E)$ there is $q\in z^B\C[z]$ with
\begin{equation}\label{eq:lift}
|q|_1\le C,\quad\sup_\Sigma|q|\le\varepsilon,\quad\|q(T')\|\le\varepsilon,\quad q(S')\in\mathcal W(E'),\quad\|q(S')-\Delta(U,V)\|<\delta .
\end{equation}
\end{proposition}

\begin{proof}
We may assume $\delta\le1$. Let $\kappa$ be the sum over $i\in I$ of the norms of the projections $E\to A_i$ along the other summands. An operator $G$ on $E^D$ that leaves each $A_i^D$ invariant has $\|G\|\le\kappa\max_i\|G|_{A_i^D}\|$, for every $D$. Assign to the $B$ pairs $\mathsf h=(i,\pm)$, $i\in I$, distinct numbers
$u_{\mathsf h}\in\{1,\frac12,\dots,\frac1B\}$. For $U,V\in\mathcal W(E)$ write $U|_{A_i}=\sum_{l=B}^{d-1}t_{l,(i,-)}T_i^l$ and $V|_{A_i}=\sum_{l=B}^{d-1}t_{l,(i,+)}T_i^l$, and let $a_{lr}$ be the coefficients of the polynomials
\[
\sum_{r=1}^Ba_{lr}w^r=\sum_{\mathsf h}t_{l,\mathsf h}\frac w{u_{\mathsf h}}\prod_{\mathsf g\ne\mathsf h}\frac{w-u_{\mathsf g}}{u_{\mathsf h}-u_{\mathsf g}}\qquad(B\le l<d),
\]
which take the value $t_{l,\mathsf h}$ at $u_{\mathsf h}$ and vanish at $0$. The $t_{l,\mathsf h}$ and hence the $a_{lr}$ are bounded by constants that depend only on the given model.

Let $\tau>0$ be small. Lemma~\ref{lem:chain}, applied to every $T_i$ with $u=u_{(i,-)}$, $v=u_{(i,+)}$, gives a common $D$ with $dD\ge2d^2+B$ and then a common $\varsigma$; let $X_i,Y_i,Z_i,W_i$ be the operators on $A_i^D$ and let $W$ act as $W_i$ on $A_i^D$. Then $\|W-S^{\oplus D}\|\le\kappa\tau$, and for small $\tau$ this is less than $\gamma$ and $\|W\|<1$. Put
\[
q_0(z)=\sum_{l=B}^{d-1}\sum_{r=1}^Ba_{lr}\varsigma^{-r}z^{l+(d-1)r}.
\]
Since $W_i^d=\varsigma Y_i$ and $l\ge B\ge r$, $\varsigma^{-r}W_i^{l+(d-1)r}=W_i^{l-r}Y_i^r$, and since $X_i,Y_i,Z_i,W_i$ are contractions, $\|W_i^{l-r}Y_i^r-X_i^{l-r}Z_i^r\|\le(l+r)\tau$. Moreover $X_i^{l-r}Z_i^r=\diag(u_{(i,-)}^rT_i^l,0,\dots,0,u_{(i,+)}^rT_i^l)$. So $\sum_{l,r}a_{lr}X_i^{l-r}Z_i^r$ is the restriction of $\diag(U,0,\dots,0,V)$ to $A_i^D$, and
\[
\|q_0(W)-\diag(U,0,\dots,0,V)\|\le\kappa\tau\sum_{l,r}|a_{lr}|(l+r)<\delta/8
\]
if $\tau$ is small, depending only on the given model and $\delta$. Fix $\tau$, $D$, $\varsigma$ and $W$ in this way.

The polynomials $q_0$, for all $U,V\in\mathcal W(E)$, form a bounded subset of a finite-dimensional subspace of $z^B\C[z]$. By Lemma~\ref{lem:small} there are a constant $C$ and polynomials $\tilde q_0\equiv q_0\pmod{z^{dD}}$ with $|\tilde q_0|_1\le C$, $\sup_\Sigma|\tilde q_0|\le\min(\varepsilon,\delta/8)$ and $\|\tilde q_0(T')\|\le\varepsilon$. As $dD\ge B$, $\tilde q_0\in z^B\C[z]$, and $\tilde q_0(W)=q_0(W)$ because
$W^{dD}=0$. Let $\theta>0$ with $C\theta<\delta/8$, and let $R,N,S'$ be as in the statement. Then $\|\tilde q_0(N)\|\le\delta/8$, so $\|\tilde q_0(W\oplus N)-\Delta(U,V)\|\le\delta/8$, and by~\eqref{eq:price} $\|\tilde q_0(S')-\Delta(U,V)\|<\delta/4$. In particular $\|\tilde q_0(S')\|\le1+\delta/4$. Let $q=\tilde q_0/(1+\delta/4)$. Then $\|q(S')\|\le1$,
$\|q(S')-\Delta(U,V)\|<\delta/2$, and~\eqref{eq:lift} follows.
\end{proof}

\subsection{Three kinds of extensions}\label{ss:ext}
Let $(E;(A_i);S)$ be a model and let $D,W,\theta$ be as in Proposition~\ref{prop:lift}. We extend the model $W$ on $E^D$ in one of three ways. In each case there are a normal operator $N$ on $R$ with $\sigma(N)\subseteq\Sigma$ and operators $\Pi_e:E'\to E$, $e\in M$, with
\begin{equation}\label{eq:retr}
\Pi_eJ=1,\qquad \Pi_eE'[e]\subseteq E[e],\qquad \Pi_e(G^{\oplus D}\oplus N)=GJ^*\quad(G\in\mathcal B(E)),
\end{equation}
and $JA_i\subseteq A'_i$ for the new summands $A'_i$. Note that $J^*x=2^{-1/2}(x_0+x_{D-1})$ and that $J^*J=1$.

\emph{(T) Test step.} $R=0$, $E'=E^D$, $A'_i=A_i^D$, $S'=W$ and $\Pi_e=J^*$. Then \eqref{eq:retr} is clear.

\emph{(N) Normal step.} Let $Z\subseteq\Sigma$ be finite and $0<\xi\le1-\max(\|W\|,\frac18)$. Let $N_0,V_0$ be as in Lemma~\ref{lem:nil} with $\varepsilon=\xi/2$, acting on $R_0$; let $R=\bigoplus_{i\in I}R_i$ be the orthogonal sum of copies of $R_0$ and $N=N_0^{\oplus I}$. Let $A'_i=A_i^D\oplus R_i$ and $\Pi_e=J^*$, which vanishes on $R$. Again~\eqref{eq:retr} is clear. The operator $W\oplus V_0^{\oplus I}$ is nilpotent on every $A'_i$, and
its distance from $W\oplus N$ is less than $\xi/2$. Its restrictions to the $A'_i$ are limits of cyclic nilpotent operators, and an operator that is changed by small amounts on every $A'_i$ changes by a small amount in norm. So there is a model $(E';(A'_i);S')$ with $\|S'-W\oplus N\|<\xi$; here $\|S'\|<1$ because $\|W\oplus N\|\le\max(\|W\|,\frac18)$. By the choice of $N_0$:
\begin{equation}\label{eq:mark}
\text{for all }i\in I\text{ and }\zeta\in Z\text{ there is a unit vector }f\in R_i\text{ with }Nf=\zeta f .
\end{equation}

\emph{(G) Graph step.} Let $\xi,\beta,\varrho>0$, $\xi<1-\|W\|$. We construct a model on $E'=E^D\oplus R$ with $\|S'-W\oplus0_R\|<\xi$ and operators $\Pi_e$ with~\eqref{eq:retr} for $N=0$ and $\|\Pi_e-J^*\|\le\beta$, such that
\begin{equation}\label{eq:column}
\begin{gathered}
\text{for }i,b,c\in I\text{ with }i\le b\vee c\text{ and }x\in A_i^D\text{ there are }y\in A'_b,\ y'\in A'_c\\
\text{with }\|x-(y+y')\|\le\varrho\|x\| .
\end{gathered}
\end{equation}
Let $m=dD$, $F=\C^m$, and let $R$ be the orthogonal sum of copies $F_t\oplus F'_t$ of $F\oplus F$, $t=(i,b,c)\in I^3$. For each $i$ let $\mathbf b_i$ be a cyclic vector of $W_i=W|_{A_i^D}$ and define $\Phi_i:F\to A_i^D$ on the standard basis by $\Phi_i\mathbf e_j=s's^{-j}W_i^j\mathbf b_i$, $0\le j<m$, with $s,s'>0$. Then $W_i\Phi_i=\Phi_iK$ with $K\mathbf e_j=s\mathbf e_{j+1}$, $K\mathbf e_{m-1}=0$, so $\|K\|\le s$. Choose first $s<\xi/2$ and then $s'$ so small that $\|\Phi_i\|\le\beta/|I|^3$ for all $i$, and then $\eta>0$ with $\eta\|\Phi_i^{-1}\|\le\varrho$ for all $i$. For $t=(i,b,c)$ put $\Psi_t=\Phi_i$ if $i\le b\vee c$, and $\Psi_t=0$ otherwise. For $f\in F$ let
\[
\mathsf U_t(f)=\Psi_tf+(f)_{F_t},\qquad\mathsf V_t(f)=(f)_{F_t}+(\eta f)_{F'_t},
\]
where $(f)_{F_t}$ is the vector $f$ in the copy $F_t$. For $j\in I$ let
\[
A'_j=A_j^D+\sum_{t=(i,j,c)}\mathsf U_t(F)+\sum_{t=(i,b,j)}\mathsf V_t(F).
\]
The map $\bigl(k,(f_t),(g_t)\bigr)\mapsto k+\sum_t\mathsf U_t(f_t)+\sum_t\mathsf V_t(g_t)$ from $E^D\oplus R$ to itself is bijective: the components in the $F'_t$ determine $g_t$, those in the $F_t$ then determine $f_t$, and then $k$ is determined. So $E'=\dot\sum_jA'_j$, and all $A'_j$ have the dimension $m+2|I|^2m$. On $R$ let $K^R=\bigoplus_t(K\oplus K)$. Since $W\Psi_t=\Psi_tK$, we have $(W\oplus K^R)\mathsf U_t(f)=\mathsf U_t(Kf)$ and $(W\oplus K^R)\mathsf V_t(f)=\mathsf V_t(Kf)$. So $W\oplus K^R$ leaves every $A'_j$ invariant, is nilpotent there, and has distance less than $\xi/2$ from $W\oplus0_R$. As before, a small change gives a model $S'$. If $i\le b\vee c$ and $x\in A_i^D$, then for $t=(i,b,c)$ and $f=\Phi_i^{-1}x$ we have $\mathsf U_t(f)-\mathsf V_t(f)=x-(\eta f)_{F'_t}$ and $\|\eta f\|\le\varrho\|x\|$. This
is~\eqref{eq:column}. For $e\in M$ let
\[
Q_e\Bigl(k+\sum_t(h_t)_{F_t}+\sum_t(l_t)_{F'_t}\Bigr)=k-\sum_{t=(i,b,c),\ b\le e,\ c\not\le e}\Psi_th_t\in E^D,\qquad \Pi_e=J^*Q_e ,
\]
where $J^*$ is restricted to $E^D$. Then $\|\Pi_e-J^*\|\le\sum_t\|\Psi_t\|\le\beta$, $\Pi_eJ=J^*J=1$, and $Q_e(G^{\oplus D}\oplus0)=G^{\oplus D}\oplus0$ gives the last part of~\eqref{eq:retr}. To see that $\Pi_eE'[e]\subseteq E[e]$ let $j\le e$. $Q_e$ is the identity on $A_j^D$. If $t=(i,j,c)$, then $Q_e\mathsf U_t(f)=0$ for $c\not\le e$, and $Q_e\mathsf U_t(f)=\Psi_tf$ for $c\le e$, which is $0$ or lies in
$A_i^D$ with $i\le j\vee c\le e$. If $t=(i,b,j)$, then $Q_e\mathsf V_t(f)=0$, because $j\le e$. So $Q_eE'[e]\subseteq E[e]^D$, and $J^*$ maps this space into $E[e]$.

\subsection{Detection}
Let $(E;(A_i);S)$ be a model and let $E'=E^D$, $S'=W$ come from a test step. For $e\in M$ let
\[
\mathcal G_e(E)=\{(z,w)\in E\times E:\ z\notin E[e],\ w\notin A_i^\perp\text{ for all }i\in I\text{ with }i\not\le e\}.
\]

\begin{lemma}\label{lem:detect}
Let $\eta>0$. There is $\varpi>0$ with the following property. Let $x,y\in E'$ with $\|x\|,\|y\|\le1/\eta$, and suppose that there is $e\in M$ such that every pair $(z,w)\in E\times E$ with $\max(\|L_-x-z\|,\|L_+y-w\|)<\eta$ belongs to $\mathcal G_e(E)$. Then there is $U\in\mathcal W(E')$ with $\operatorname{Re}\ip{Ux}y\ge\varpi$.
\end{lemma}

\begin{proof}
Let $(x,y)$ and $e$ be as described. Then $(L_-x,L_+y)\in\mathcal G_e(E)$. Since $x_0\notin E[e]$, there is $i\not\le e$ such that the component $x^{(i)}\in A_i^D$ of $x$ has nonzero first entry. Since $y_{D-1}\notin A_i^\perp$, there is $g\in A_i$ with $\ip g{y_{D-1}}\ne0$. By Lemma~\ref{lem:chain} there is $q\in z^B\C[z]$ with $q(W|_{A_i^D})x^{(i)}=(0,\dots,0,g)$. Let $U_0$ act as
$q(W|_{A_i^D})$ on $A_i^D$ and as $0$ on the other $A_j^D$. Then $\ip{U_0x}y=\ip g{y_{D-1}}\ne0$, and a multiple $U$ of $U_0$ lies in $\mathcal W(E')$ and satisfies $\operatorname{Re}\ip{Ux}y>0$. For fixed $e$ the condition on $(x,y)$ says that $\max(\|L_-x-z\|,\|L_+y-w\|)\ge\eta$ for all $(z,w)\notin\mathcal G_e(E)$. So the set of the pairs $(x,y)$ in question is a finite union, over $e\in M$, of compact sets, and $\operatorname{Re}\ip{Ux'}{y'}$ is bounded below by half of its value at $(x,y)$ for $(x',y')$ near $(x,y)$. By compactness finitely
many operators $U$ suffice for all these pairs, and this gives $\varpi$.
\end{proof}

\subsection{The recursion}\label{ss:rec}
Let $\tau_k=1/(k+1)$ and $\beta_k=2^{-k-2}$ for $k\ge0$; then $\prod_k(1+\beta_k)\le2$. Let $Z_k\subseteq\Sigma$ be finite sets such that every point of $\Sigma$ has distance at most $\tau_k$ from $Z_k$. We construct models $(E_k;(A_{i,k});S_k)$ with blocks of dimension $d_k$, and numbers $v_k,r_k>0$. Here $v_k$ will bound the distance of the limit operator from the $k$-th approximation, see~\eqref{eq:T}, and $r_k$ the sum of the errors in~\eqref{eq:split} from the $k$-th step on. The operators and
sets of Subsections~\ref{ss:models} and~\ref{ss:ext} for the passage from $E_k$ to $E_{k+1}$ get the index $k$; in particular $E_{k+1}=E_k^{D_k}\oplus R_k$ with the normal operator $N_k$ on $R_k$, and $\mathcal W_k=\mathcal W(E_k)$.

\emph{Start.} $E_0$ is the orthogonal sum of $|I|$ copies of $\C^{B+2}$, $S_0$ is $\frac18$ times the forward shift on every copy, and $r_0=1$.

\emph{Choice of $v_k$.} When the $k$-th model is known (and, for $k\ge1$, the constant $C_k$ below), choose $v_k>0$ with
\begin{equation}\label{eq:vk}
\begin{gathered}
v_k\le\tau_k,\qquad v_k\le v_{k-1}/2\ \text{ and }\ C_kv_k\le\tau_k\quad(k\ge1),\\
v_k\,\max\bigl(\tau_k^{-1},\,\|(S_k-\zeta)^{-1}\|\bigr)\le\tfrac12\quad\text{for all }\zeta\in\C\text{ with }\dist(\zeta,\Sigma)\ge\tau_k .
\end{gathered}
\end{equation}
This is possible, since $S_k$ is nilpotent and $0\in\Sigma$, so $\|(S_k-\zeta)^{-1}\|$ is bounded on the set of these $\zeta$.

\emph{Step from $k$ to $k+1$.} Apply Proposition~\ref{prop:lift} to the $k$-th model with $\gamma=v_k/4$, $\delta=r_k/2$ and $\varepsilon=\tau_{k+1}$. This gives $D_k,W_k,\theta_k$ and a constant $C=:C_{k+1}$. Let $0<\xi_k<\min(\theta_k,v_k/4,1-\|W_k\|)$.
\begin{itemize}
\item If $k\equiv0$ modulo $3$, make a test step. Let $\varpi_k$ be the number $\varpi$ of Lemma~\ref{lem:detect} for $\eta=\tau_k$, and put $r_{k+1}=\min(r_k/2,\varpi_k\tau_k/4)$.
\item If $k\equiv1$, make a graph step with $\xi=\xi_k$, $\beta=\beta_k$, $\varrho=\tau_k$, and put $r_{k+1}=r_k/2$.
\item If $k\equiv2$, make a normal step with $Z=Z_k$ and $\xi=\xi_k$, which is possible since $\xi_k<\min(1-\|W_k\|,\frac14)$, and put $r_{k+1}=r_k/2$.
\end{itemize}
Put $N_k=0$ in the first two cases, and for $G\in\mathcal B(E_k)$ let
\[
\rho_k(G)=G^{\oplus D_k}\oplus0_{R_k},\qquad\tilde\rho_k(G)=G^{\oplus D_k}\oplus N_k .
\]
Then
\begin{equation}\label{eq:step}
\|S_{k+1}-\tilde\rho_k(S_k)\|\le\|S_{k+1}-W_k\oplus N_k\|+\|W_k-S_k^{\oplus D_k}\|\le v_k/2 ,
\end{equation}
and by~\eqref{eq:lift} for all $U,V\in\mathcal W_k$ there is $q\in z^B\C[z]$ with
\begin{equation}\label{eq:split}
\begin{gathered}
|q|_1\le C_{k+1},\qquad\sup_\Sigma|q|\le\tau_{k+1},\qquad\|q(T')\|\le\tau_{k+1},\\
q(S_{k+1})\in\mathcal W_{k+1},\qquad\|q(S_{k+1})-\Delta_k(U,V)\|\le r_k/2\le r_k-r_{k+1}.
\end{gathered}
\end{equation}
The $k$-th step uses only $\Sigma$, $T'$, $Z_k$, the $k$-th model, $v_k$ and $r_k$; so the recursion is well defined. The dimensions $d_k$ increase strictly.

\subsection{The limit}
We regard $E_k$ as a subspace of $E_{k+1}$ by means of the isometry $J_k$, and let $\HH$ be the completion of $\bigcup_kE_k$, a separable infinite-dimensional Hilbert space. Let $\mathsf P_k$ be the orthogonal projection of $\HH$ onto $E_k$. The maps $L_{k,\pm}:E_{k+1}\to E_k$ are the identity on $E_k$.

Let $G\in\mathcal B(E_k)$. We have $\rho_k(G)J_k=J_kG=\tilde\rho_k(G)J_k$. Therefore the operators $\rho_{m-1}\cdots\rho_k(G)$ on $E_m$, $m\ge k$, define an operator $\hat G$ on $\HH$ with $\|\hat G\|=\|G\|$ and $\hat G|_{E_k}=G$. Likewise $\tilde\rho_{m-1}\cdots\tilde\rho_k(S_k)$, $m\ge k$, define an operator $\tilde S_k$ on $\HH$ with $\tilde S_k|_{E_k}=S_k$ and
$\|\tilde S_k\|\le1$, since $\|N_j\|\le1/8$. Because $\tilde\rho_j(G)-\tilde\rho_j(G')=\rho_j(G-G')$, \eqref{eq:step} gives $\|\tilde S_{k+1}-\tilde S_k\|\le v_k/2$. Since $v_{j+1}\le v_j/2$, the limit
\begin{equation}\label{eq:T}
T=\lim_k\tilde S_k\quad\text{exists in norm, and}\quad\|T-\tilde S_k\|\le v_k,\quad\|T\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
Let $k\ge1$, and let $q$ be a polynomial with $q(0)=0$, $|q|_1\le C_k$ and $\sup_\Sigma|q|\le\tau_k$. Then $\|\widehat{q(S_k)}-q(T)\|\le2\tau_k$.
\end{lemma}

\begin{proof}
By~\eqref{eq:price}, \eqref{eq:T} and~\eqref{eq:vk}, $\|q(\tilde S_k)-q(T)\|\le C_kv_k\le\tau_k$. Let $Y_m$ be the restriction of $q(\tilde S_k)-\widehat{q(S_k)}$ to $E_m$, $m\ge k$. Then $Y_k=0$ and $Y_{m+1}=Y_m^{\oplus D_m}\oplus q(N_m)$, and $\|q(N_m)\|\le\sup_\Sigma|q|$, as $N_m$ is normal with $\sigma(N_m)\subseteq\Sigma$ (or
$N_m=0$ and $q(0)=0$). So $\|Y_m\|\le\tau_k$ for all $m$.
\end{proof}

For $e\in M$ and $m>k$ the products $\Pi_{e}^{(k)}\Pi_e^{(k+1)}\cdots \Pi_e^{(m-1)}:E_m\to E_k$ of the operators in~\eqref{eq:retr} are compatible, because $\Pi_e^{(m)}J_m=1$, and have norm at most $\prod_j(1+\beta_j)\le2$. They define $\Pi_{e,k}:\HH\to E_k$ with
\begin{equation}\label{eq:R}
\|\Pi_{e,k}\|\le2,\quad \Pi_{e,k}|_{E_k}=1,\quad \Pi_{e,k}\tilde S_k=S_k\mathsf P_k,\quad\|\Pi_{e,k}-\mathsf P_k\|\le2\sum_{j\ge k}\beta_j=2^{-k}.
\end{equation}
For the third formula use $\Pi_e^{(m)}\tilde\rho_m(G)=GJ_m^*$ repeatedly and $J_k^*J_{k+1}^*\cdots J_{m-1}^*=\mathsf P_k|_{E_m}$. For the fourth, $\|\Pi_e^{(j)}-J_j^*\|\le\beta_j$ implies that the products of the $\Pi_e^{(j)}$ and of the $J_j^*$, $k\le j<m$, differ by at most $\prod_{j\ge k}(1+\beta_j)-1\le2\sum_{j\ge k}\beta_j$; the last inequality holds because $\sum_j\beta_j\le\frac12$ and $e^x-1\le2x$ for $0\le x\le\frac12$.

\subsection{The prescribed subspaces}\label{ss:prescribed}
For $e\in M$ let $\HH_e$ be the closure of $\bigcup_kE_k[e]$; this union is increasing because $A_{i,k}\subseteq A_{i,k+1}$. For $x\in E_k[e]$ and $m\ge k$ we have $\tilde S_mx=S_mx\in E_m[e]$, so $\HH_e\in\Lat T$. By~\eqref{eq:retr}, $\Pi_{e,k}\HH_e\subseteq E_k[e]$, hence
\begin{equation}\label{eq:cut}
\HH_e\cap E_k=E_k[e].
\end{equation}
If $\HH_e\subseteq\HH_f$ and $e\ne0$, then $A_{e,0}\subseteq E_0[f]$, so $e\le f$. Clearly $e\le f$ implies $\HH_e\subseteq\HH_f$. If $e<f$, then $A_{f,k}\cap\HH_e=A_{f,k}\cap E_k[e]=0$ for all $k$, so $\dim\HH_f/\HH_e\ge d_k$ for all $k$, that is, $\dim\HH_f\ominus\HH_e=\infty$.

For $b\in I$ let $\mathcal K_b$ be the closure of $\bigcup_kA_{b,k}$. Let $i,b,c\in I$ with $i\le b\vee c$, and let $x\in A_{i,k}$. For every $m\ge k$ with $m\equiv1$ modulo $3$ we have $J_mx\in A_{i,m}^{D_m}$, and~\eqref{eq:column} shows that the distance of $x$ from $A_{b,m+1}+A_{c,m+1}$ is at most $\tau_m\|x\|$. So $x\in\overline{\mathcal K_b+\mathcal K_c}$. For $c=b$ this gives $\HH_b=\mathcal K_b$, and
then in general
\begin{equation}\label{eq:join}
\HH_b=\overline{\bigcup_kA_{b,k}}\quad(b\in I),\qquad\HH_{b\vee c}=\overline{\HH_b+\HH_c}\quad(b,c\in M).
\end{equation}

\subsection{There are no other invariant subspaces}\label{ss:excl}
\begin{proposition}\label{prop:excl}
Every element of $\Lat(T'\oplus T)$ has the form $N'\oplus\HH_e$ with $N'\in\Lat T'$ and $e\in M$. In particular $\Lat T=\{\HH_e:e\in M\}$.
\end{proposition}

\begin{proof}
Let $\mathcal N\in\Lat(T'\oplus T)$. By~\eqref{eq:join} the set of the $e\in M$ with $0\oplus\HH_e\subseteq\mathcal N$ has a greatest element, which we call $e$. We show that
\begin{equation}\label{eq:second}
v\in\HH_e\qquad\text{for all }(v',v)\in\mathcal N .
\end{equation}
Then $(0,v)\in\mathcal N$ and $(v',0)\in\mathcal N$ for all $(v',v)\in\mathcal N$, and $\mathcal N=N'\oplus\HH_e$ with $N'=\{v':(v',0)\in\mathcal N\}$. The last claim is the case $N'=0$, since $0\oplus N\in\Lat(T'\oplus T)$ for $N\in\Lat T$.

Suppose that $(v',v)\in\mathcal N$ and $v\notin\HH_e$. Then $e\ne1$. Let $\mathcal V$ be the space of all $w\in\HH$ for which there is $w'\in\HH'$ with $(w',w)\in\mathcal N^\perp$. If $i\in I$ and $i\not\le e$, then $0\oplus\HH_i\not\subseteq\mathcal N$, so there are $y\in\HH_i$ and $(w',w)\in\mathcal N^\perp$ with $\ip yw\ne0$; hence
$\mathcal V\not\subseteq\HH_i^\perp$. A complex vector space is not a finite union of proper subspaces; so there is $w\in\mathcal V$ with $w\notin\HH_i^\perp$ for all $i\not\le e$. Fix $w'$ with $(w',w)\in\mathcal N^\perp$. By~\eqref{eq:join} there is $m_0$ with $w\notin A_{i,m_0}^\perp$ for these $i$. Since $\HH_e$ and the spaces
$A_{i,m_0}^\perp$ are closed, there is $h\in(0,1]$ such that
\[
\|z-v\|<4h,\ \|z'-w\|<4h\quad\Longrightarrow\quad z\notin\HH_e,\ z'\notin A_{i,m_0}^\perp\ (i\not\le e).
\]
If, moreover, $z,z'\in E_k$ with $k\ge m_0$, then $(z,z')\in\mathcal G_e(E_k)$. For vectors $x,y$ let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Choose $k\equiv0$ modulo $3$, $k\ge m_0$, so large that $\tau_k\le h$ and $\max(\|(v,w)\|^2,\|v\|+2h,\|w\|+2h)\le k+1=1/\tau_k$, and that there are $v^\circ,w^\circ\in E_k$ with $\|v^\circ-v\|,\|w^\circ-w\|<h/4$. Put $s=k+1$,
$\varpi=\varpi_k$ and $K_0=\varpi/h^2$.

\emph{Step 1. For all $x,y\in E_s$ there is $U\in\mathcal W_s$ with}
\[
\varpi\le\operatorname{Re}\ip{Ux}y+K_0\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|^2\ge h^2$, take $U=0$. Otherwise $\|x\|,\|y\|\le1/\tau_k$. Since $L_{k,\pm}$ is the identity on $E_k$ and has norm at most $\sqrt2$, $\|L_{k,-}x-v\|\le\sqrt2h+h/4<2h$ and $\|L_{k,+}y-w\|<2h$. So all $(z,z')\in E_k\times E_k$ with $\max(\|L_{k,-}x-z\|,\|L_{k,+}y-z'\|)<\tau_k\le h$ belong to $\mathcal G_e(E_k)$, and Lemma~\ref{lem:detect} applies.

\emph{Step 2. For all $n\ge s$ and $x,y\in E_n$ there is $U\in\mathcal W_n$ with}
\begin{equation}\label{eq:prop}
\varpi\le\operatorname{Re}\ip{Ux}y+K_0\,\|(x-v^\circ,y-w^\circ)\|^2+(r_s-r_n)\,\|(x,y)\|^2,
\end{equation}
\emph{and for $n>s$ there is a polynomial $q$ with $\|\hat U-q(T)\|\le2\tau_n$ and $\|q(T')\|\le\tau_n$.} For $n=s$ this is Step~1. Suppose it holds for $n$, and let $x,y\in E_{n+1}$. Apply it to $(L_{n,-}x,L_{n,-}y)$ and to $(L_{n,+}x,L_{n,+}y)$, and let $U_-,U_+\in\mathcal W_n$ be the operators obtained. Take the mean of the two inequalities. By~\eqref{eq:average} the first terms give
$\operatorname{Re}\ip{\Delta_n(U_-,U_+)x}y$. By~\eqref{eq:energy} the mean of $\|(L_{n,\pm}x,L_{n,\pm}y)\|^2$ is at most $\|(x,y)\|^2$, and since $L_{n,\pm}v^\circ=v^\circ$ and $L_{n,\pm}w^\circ=w^\circ$, the mean of $\|(L_{n,\pm}x-v^\circ,L_{n,\pm}y-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $U=q(S_{n+1})$ with $q$ from~\eqref{eq:split} for $U_-,U_+$. Replacing $\Delta_n(U_-,U_+)$ by $U$ changes the first term by at most $(r_n-r_{n+1})\|x\|\|y\|\le(r_n-r_{n+1})\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $n+1$, and the last claim follows from Lemma~\ref{lem:cert} and~\eqref{eq:split}.

\emph{Step 3: conclusion.} Let $x_n,y_n\in E_n$ with $x_n\to v$, $y_n\to w$, and let $U_n\in\mathcal W_n$ and $q_n$ be as in Step~2 for $(x_n,y_n)$, $n>s$. Since $(q_n(T')v',q_n(T)v)\in\mathcal N$ and $(w',w)\in\mathcal N^\perp$,
\[
|\ip{q_n(T)v}w|=|\ip{q_n(T')v'}{w'}|\le\tau_n\|v'\|\|w'\|.
\]
As $\|\hat U_n\|\le1$ and $\hat U_n|_{E_n}=U_n$,
\[
|\ip{U_nx_n}{y_n}|\le\|x_n-v\|\|y_n\|+\|v\|\|y_n-w\|+2\tau_n\|v\|\|w\|+\tau_n\|v'\|\|w'\|\longrightarrow0 .
\]
Passing to the limit in~\eqref{eq:prop} and using $r_n>0$ we get
\[
\varpi\le K_0\,\|(v-v^\circ,w-w^\circ)\|^2+r_s\,\|(v,w)\|^2\le\frac\varpi{h^2}\cdot\frac{2h^2}{16}+\frac{\varpi\tau_k}4\cdot\frac1{\tau_k}<\varpi ,
\]
a contradiction. This proves~\eqref{eq:second}.
\end{proof}

By Proposition~\ref{prop:excl}, \eqref{eq:cut} and the lines after~\eqref{eq:cut}, $e\mapsto\HH_e$ is an isomorphism of $M$ onto $\Lat T$, and all gaps are infinite-dimensional. Since the spaces $N'\oplus\HH_e$ are invariant,~\eqref{eq:split-sum} is proved.

\subsection{General position and spectrum}
\begin{proof}[End of the proof of Theorem~\ref{thm:base}]
Let $\lambda\in\Sigma$ and $c\not\le d$ in $M$. For $k\equiv2$ modulo $3$ choose $\zeta_k\in Z_k$ with $|\zeta_k-\lambda|\le\tau_k$ and, by~\eqref{eq:mark}, a unit vector $f=f_k\in R_{k,c}$ with $N_kf=\zeta_kf$, where $R_k=\bigoplus_{i\in I}R_{k,i}$ is the decomposition from the normal step. Then $f\in A_{c,k+1}\subseteq\HH_c$. As $E_{k+1}[d]=E_k[d]^{D_k}\oplus\bigoplus_{i\le d}R_{k,i}$ and $c\not\le d$, $f\perp E_{k+1}[d]$. Let
$y=y_k=\Pi_{d,k+1}^*f$. By~\eqref{eq:R} and~\eqref{eq:retr}:
\begin{itemize}
\item $y\perp\HH_d$, because $\ip xy=\ip{\Pi_{d,k+1}x}f$ and $\Pi_{d,k+1}\HH_d\subseteq E_{k+1}[d]$;
\item $\ip fy=\ip{\Pi_{d,k+1}f}f=1$, so $\|P_cy\|\ge1$, where $P_c$ is the projection onto $\HH_c$; and $\|y\|\le2$;
\item $\|y-f\|\le2^{-k-1}$, since $\mathsf P_{k+1}f=f$.
\end{itemize}
For $x\in\HH$ we have, by~\eqref{eq:R},
\[
\ip{Tx}y=\ip{\Pi_{d,k+1}(T-\tilde S_{k+1})x}f+\ip{S_{k+1}\mathsf P_{k+1}x}f .
\]
The first term is at most $2v_{k+1}\|x\|$. For the second, $\tilde\rho_k(S_k)^*f=N_k^*f=\bar\zeta_kf$ and~\eqref{eq:step} give $\|S_{k+1}^*f-\bar\zeta_kf\|\le v_k/2$. So $\|T^*y-\bar\zeta_kf\|\le2v_{k+1}+v_k/2$, and
\[
\|(T-\lambda)^*y_k\|\le2v_{k+1}+v_k/2+|\zeta_k|\,\|y-f\|+|\zeta_k-\lambda|\,\|y\|\longrightarrow0\qquad(k\to\infty).
\]
If $\HH_c\subseteq(T-\lambda)\HH+\HH_d$, then $(1-P_d)\HH_c\subseteq\ran(1-P_d)(T-\lambda)$, so $(1-P_d)P_c=(1-P_d)(T-\lambda)Q$ for a bounded $Q$, by Douglas' lemma \cite{Dou66}. For $y\perp\HH_d$ this would give $\|P_cy\|=\|Q^*(T-\lambda)^*y\|\le\|Q\|\|(T-\lambda)^*y\|$, which is false for $y=y_k$ and large $k$. This proves~\eqref{eq:gp}. With $c=1$ and
$d=0$ we get $(T-\lambda)\HH\ne\HH$; so $\Sigma\subseteq\sigma(T)$.

Conversely let $\zeta\notin\Sigma$ and choose $k$ with $\tau_k\le\dist(\zeta,\Sigma)$. For all $m\ge k$ the restriction of $\tilde S_k-\zeta$ to $E_m$ is, after a permutation of the summands, an orthogonal sum of copies of $S_k-\zeta$ and of the $N_j-\zeta$, $k\le j<m$ (where the zero operators $N_j$ satisfy $\|(N_j-\zeta)^{-1}\|=|\zeta|^{-1}\le\dist(\zeta,\Sigma)^{-1}$, as $0\in\Sigma$). The norms of the inverses are bounded
by $\max(\tau_k^{-1},\|(S_k-\zeta)^{-1}\|)$. So $\tilde S_k-\zeta$ is invertible with this bound for its inverse, and by~\eqref{eq:vk} and~\eqref{eq:T} $T-\zeta$ is invertible. Hence $\sigma(T)=\Sigma$.
\end{proof}

\section{Restriction to operator ranges}\label{sec:ranges}

In this section $T$ is a bounded operator on a separable Hilbert space $\HH$, $M$ is a finite lattice with at least two elements, $m\mapsto\HH_m$ is an isomorphism of $M$ onto $\Lat T$, and all gaps are infinite-dimensional. Let $P_m$ be the orthogonal projection onto $\HH_m$ and $T_m=T|_{\HH_m}$. We construct Hilbert spaces $\Rr$ with
$T^r\HH\subseteq\Rr\subseteq\HH$ for which the restriction of $T$ has prescribed one-dimensional gaps with eigenvalue $0$. The construction is that of \cite[Section~9]{Tom26}, where $T$ is quasinilpotent; this assumption is not needed. To keep the paper self-contained we repeat \cite[Lemmas~9.5 and~9.6, Theorem~9.8]{Tom26} and their proofs, with small changes, as Lemmas~\ref{lem:genposeq} and~\ref{lem:codim} and Theorem~\ref{thm:functor}. Related ideas are the transfer of transitivity between products $XY$ and $YX$ in \cite{Mar26} and the study of invariant operator ranges in \cite{NRRR79}.

\subsection{General position}

The subspaces $T^{-1}\HH_m\supseteq\HH_m$ and $\overline{T\HH_m}\subseteq\HH_m$ belong to $\Lat T$. If one of them were different from $\HH_m$, then $T$ would map the upper end of some gap of $\Lat T$ into its lower end, and
every closed subspace between the two ends would be invariant, which is impossible. Hence
\begin{equation}\label{eq:TinvH}
T^{-1}\HH_m=\HH_m\quad\text{and}\quad\overline{T\HH_m}=\HH_m\qquad(m\in M).
\end{equation}
In particular $T$ and $T_m^*$ are injective, and \eqref{eq:TinvH} holds for the powers of $T$.

We say that $T$ is \emph{in general position} if $\HH_c\not\subseteq T\HH+\HH_d$ whenever $c\not\le d$. For an operator as in Theorem~\ref{thm:base} this holds for $T-\lambda$ in place of $T$, for every $\lambda\in\Sigma$.

\begin{lemma}\label{lem:genposeq}
Let $c,d\in M$. Then $\HH_c\subseteq T\HH+\HH_d$ if and only if $P_ca\in\ran T_c^*$ for all $a\in\HH_d^\perp$.
\end{lemma}

\begin{proof}
Let $\bar T$ be the compression of $T$ to $\HH_d^\perp$; it is injective by~\eqref{eq:TinvH}, and $q=(1-P_d)|_{\HH_c}$ satisfies $qT_c=\bar Tq$. The first condition says that $\ran q\subseteq\ran\bar T$, the second that $\ran q^*\subseteq\ran T_c^*$, because $q^*=P_c|_{\HH_d^\perp}$. If the first holds, then $q=\bar TZ$ with a bounded $Z:\HH_c\to\HH_d^\perp$ by the closed graph theorem, and
$\bar TZT_c=qT_c=\bar Tq$ gives $q=ZT_c$, which implies the second. If the second holds, then likewise $q=ZT_c$ with a bounded $Z:\HH_c\to\HH_d^\perp$, and $\bar TZT_c=\bar Tq=qT_c=ZT_cT_c$. Since $\ran T_c$ is dense in $\HH_c$, it follows that $\bar TZ=ZT_c=q$, which implies the first.
\end{proof}

\begin{lemma}\label{lem:codim}
Let $T$ be in general position and $c\not\le d$. Then $\{x\in\HH_c:x\in T\HH+\HH_d\}$ has infinite codimension in $\HH_c$, and
$\{a\in\HH_d^\perp:P_ca\in\ran T_c^*\}$ has infinite codimension in $\HH_d^\perp$.
\end{lemma}

\begin{proof}
Both spaces are operator ranges, namely images of closed subspaces of $\HH\oplus\HH_d\oplus\HH_c$ and $\HH_c\oplus\HH_d^\perp$ under coordinate maps, and an operator range of finite codimension is closed
\cite{FW71}. The first contains $T\HH_c$, which is dense in $\HH_c$. The second contains $T^*\HH_d^\perp$, because $P_cT^*=T_c^*P_c$, and this is dense in $\HH_d^\perp$ since the compression $\bar T$ of $T$ to $\HH_d^\perp$ is injective by~\eqref{eq:TinvH}. So finite codimension would imply $\HH_c\subseteq T\HH+\HH_d$ in the first case and, by Lemma~\ref{lem:genposeq}, also in the second.
\end{proof}

\subsection{Realizing diagrams of modules}
\begin{theorem}\label{thm:functor}
Let $T$ be in general position, let $F:M\to\Mod$ be a functor with $F(0)=0$, and let $r\ge1$ satisfy $z^rF(m)=0$ for all $m$. There is a separable Hilbert space $\Rr\subseteq\HH$, continuously included, with $T^r\HH\subseteq\Rr$ and $T\Rr\subseteq\Rr$ and the following property. Let $\mathcal X_m$ be the closure of $T^r\HH_m$ in $\Rr$ and
$\mathcal Y_m=\Rr\cap\HH_m$. There are isomorphisms $\mathcal Y_m/\mathcal X_m\cong F(m)$, natural in $m\in M$, under which $T$ acts as $z$.
\end{theorem}

\begin{proof}
Put $B=T^r$. We add to $B\HH$ the finitely many vectors $T^ax_i$, $0\le a<r$, with one vector $x_i$ for each generator of $F$. The relations of $F$ are imposed by the norm of $\Rr$: because of the series in the definition of $\Theta$ below, certain combinations of the $T^ax_i$ are limits in $\Rr$ of elements of $B\HH_m$. The functionals $f_l$ show that no further relations arise, and the choice of the rates in Step~3 shows that $\Rr\cap\HH_m$ is not larger than it should be.

\emph{Step 1: generators.} Choose $c_1,\dots,c_p\in M\setminus\{0\}$, possibly with repetitions ($p=0$ if $F=0$), and $g_i\in F(c_i)$ such that each $F(m)$ is generated by the elements $F(c_i\to m)g_i$ with $c_i\le m$. Let $V$ be the module with basis
$z^aX_i$ ($0\le a<r$, $1\le i\le p$) and $z\cdot z^{r-1}X_i=0$, with the inner product that makes this basis orthonormal, and let $V_m\subseteq V$ be the submodule spanned by the $z^aX_i$ with $c_i\le m$; so $V_0=0$. The module maps $V_m\to F(m)$,
$X_i\mapsto F(c_i\to m)g_i$, are onto and natural in $m$. Let $N_m$ be their kernels; $N_m\subseteq N_{m'}$ for $m\le m'$. Let $(m_j,w_j)$, $1\le j\le q$, list the pairs with $m_j\in M$ and $w_j$ in a fixed basis of $N_{m_j}$.

By Lemma~\ref{lem:codim}, and since a complex vector space is not a finite union of proper subspaces, we can choose successively $x_i\in\HH_{c_i}$ with $x_i\notin T\HH+\HH_m+\spn\{x_1,\dots,x_{i-1}\}$ for all $m$ with $c_i\not\le m$. Define $\iota:V\to\HH$ by
$\iota(z^aX_i)=T^ax_i$; then $\iota(V_m)\subseteq\HH_m$. We claim that
\begin{equation}\label{eq:Gen}
s\in V,\ \iota(s)\in B\HH+\HH_m\quad\Longrightarrow\quad s\in V_m.
\end{equation}
Otherwise there are $h\in\HH$ and polynomials $\phi_i$ of degree less than $r$, for the $i$ with $c_i\not\le m$ and not all zero, with $\sum_i\phi_i(T)x_i-T^rh\in\HH_m$. Let $a<r$ be the least order of vanishing of the $\phi_i$ at $0$ and $\phi_i=z^a\psi_i$. By~\eqref{eq:TinvH},
$\sum_i\psi_i(T)x_i-T^{r-a}h\in\HH_m$, so $\sum_i\psi_i(0)x_i\in T\HH+\HH_m$ with some $\psi_i(0)\ne0$. The largest such $i$ contradicts the choice of $x_i$.

Let $u:V\to\HH$ be the linear map with $u(z^{r-1}X_i)=x_i$ and $u(z^aX_i)=0$ for $a<r-1$, and put $u_0=0$, $u_{a+1}(s)=Tu_a(s)+u(z^as)$. Then $T\iota(s)=\iota(zs)+Bu(s)$ and
\begin{equation}\label{eq:Tiota}
T^a\iota(s)=\iota(z^as)+Bu_a(s)\qquad(a\ge0),
\end{equation}
and $u_a(s)\in\HH_m$ for $s\in V_m$.

\emph{Step 2: functionals.} Let $(d_l,b_l)$, $1\le l\le q'$, be pairs such that for each $m\in M$ the $b_l$ with $d_l=m$ form a basis of the orthogonal complement $V_m\ominus N_m$. By Lemma~\ref{lem:codim} we can choose successively $f_l\in\HH_{d_l}^\perp$ with
$P_ef_l\notin\ran T_e^*+\spn\{P_ef_1,\dots,P_ef_{l-1}\}$ for all $e\in M$ with $e\not\le d_l$. For $1\le j\le q$ and $0\le a<r$ put $\sigma_{jal}=\ip{u_a(w_j)}{f_l}+\ip{z^aw_j}{b_l}$. We claim that for every $j$ and every $\varepsilon>0$ there is
$h\in\HH_{m_j}$ with
\begin{equation}\label{eq:Sel}
\|\iota(w_j)-Bh\|<\varepsilon\quad\text{and}\quad\ip{T^ah}{f_l}=\sigma_{jal}\quad(0\le a<r,\ 1\le l\le q').
\end{equation}
Let $e=m_j$ and let $\mathcal D$ be the range of the linear map $h\mapsto(Bh,(\ip{T^ah}{f_l})_{a,l})$ from $\HH_e$ to $\HH_e\oplus\C^{rq'}$. The projections of $\mathcal D$ and $\overline{\mathcal D}$ to the finite-dimensional second
summand coincide, so the elements of $\mathcal D$ with second component $(\sigma_{jal})$ are dense in those of $\overline{\mathcal D}$; hence it suffices that $(\iota(w_j),(\sigma_{jal}))\in\overline{\mathcal D}$. Let $(v,(\beta_{al}))$ be orthogonal to $\mathcal D$, that is, $T_e^{*r}v+\sum_{a,l}\beta_{al}T_e^{*a}P_ef_l=0$. If $e\le d_l$, then $P_ef_l=0$. If some
$\beta_{al}$ with $e\not\le d_l$ is nonzero, let $a_0$ be the least such $a$; cancelling the injective $T_e^{*a_0}$ we get $\sum_l\beta_{a_0l}P_ef_l\in\ran T_e^*$, the sum over the $l$ with $e\not\le d_l$, and the largest $l$ with $\beta_{a_0l}\ne0$ contradicts the choice
of $f_l$. So $\beta_{al}=0$ whenever $e\not\le d_l$, and then $v=0$. If $e\le d_l$, then $z^aw_j\in N_e\subseteq N_{d_l}$ and $u_a(w_j)\in\HH_e\subseteq\HH_{d_l}$, so $\sigma_{jal}=0$. Hence $(\iota(w_j),(\sigma_{jal}))$ is orthogonal to $(v,(\beta_{al}))$.

\emph{Step 3: the space $\Rr$.} For vectors $h_{jn}\in\HH_{m_j}$ ($1\le j\le q$, $n\ge1$), chosen below, put $\omega_{jn}=\iota(w_j)-Bh_{jn}\in\HH_{m_j}$ and
\[
\Theta(h,s,\gamma)=Bh+\iota(s)+\sum_{j,a,n}\gamma_{jan}2^nT^a\omega_{jn},\qquad(h,s,\gamma)\in\mathcal E:=\HH\oplus V\oplus\ell^2,
\]
where $1\le j\le q$, $0\le a<r$ and $n\ge1$. Let $[B,\iota]:\HH\oplus V\to\HH$ be the map $(h,s)\mapsto Bh+\iota(s)$. For $m\in M$ let $\Lambda_m=(1-P_m)[B,\iota]$, let $Q_m$ be the projection of $\HH\oplus V$ onto $(\ker\Lambda_m)^\perp$, and for $t>0$ let
$G_{m,t}=(\Lambda_m^*\Lambda_m+t^{-1})^{-1}\Lambda_m^*\Lambda_m$. Then $G_{m,t}\to Q_m$ strongly as $t\to\infty$, and $\|G_{m,t}\xi\|\le t^{1/2}\|\Lambda_m\xi\|$ for
$\xi\in\HH\oplus V$, because $\|(\Lambda_m^*\Lambda_m+t^{-1})^{-1}\Lambda_m^*\|\le t^{1/2}$. Put
\[
g_{jan}=\bigl(T^ah_{jn}-u_a(w_j),\,-z^aw_j\bigr)\in\HH\oplus V;\qquad\text{by~\eqref{eq:Tiota}, }[B,\iota]g_{jan}=-T^a\omega_{jn}.
\]
We choose numbers $t_1\le t_2\le\cdots$ with $t_n\ge n$ and the $h_{jn}$ recursively. When the $h_{jn'}$ with $n'<n$ are chosen, let $t_n$ be so large that
\begin{equation}\label{eq:R1}
\|(G_{m,t_n}-Q_m)g_{jan'}\|\le4^{-n}\qquad(m\in M,\ 1\le j\le q,\ 0\le a<r,\ n'<n),
\end{equation}
and then, by~\eqref{eq:Sel}, choose $h_{jn}\in\HH_{m_j}$ with
\begin{equation}\label{eq:R2}
\|T^a\omega_{jn}\|\le4^{-n}t_n^{-1/2}\quad\text{and}\quad\ip{T^ah_{jn}}{f_l}=\sigma_{jal}\qquad(0\le a<r,\ 1\le l\le q').
\end{equation}
So $\Theta$ is bounded. Let $\Rr=\ran\Theta$ with the quotient norm of $\mathcal E/\ker\Theta$. The inclusion $\Rr\subseteq\HH$ is bounded and $\|Bh\|_{\Rr}\le\|h\|$. For $\gamma\in\ell^2$ let $\gamma'_{jan}=\gamma_{j,a-1,n}$ for
$a\ge1$ and $\gamma'_{j0n}=0$. Then
\[
T\Theta(h,s,\gamma)=\Theta\Bigl(Th+u(s)+\sum_{j,n}\gamma_{j,r-1,n}2^n\omega_{jn},\ zs,\ \gamma'\Bigr),
\]
so $T\Rr\subseteq\Rr$, and $T|_{\Rr}$ is bounded. As a quotient of $\HH\oplus V\oplus\ell^2$ the space $\Rr$ is separable.

\emph{Step 4: density.} For $m\in M$ let $\mathcal E_m$ be the set of $(h,s,\gamma)\in\Theta^{-1}(\HH_m)$ such that $\gamma$ has finite support. We show that $\mathcal E_m$ is dense in
$\Theta^{-1}(\HH_m)$. With $\mathbf 1_{jan}$ the unit vectors of $\ell^2$, we have
\begin{equation}\label{eq:gammavec}
\Gamma_{jan}:=(2^ng_{jan},\mathbf 1_{jan})\in\ker\Theta .
\end{equation}
Let $(h,s,\gamma)\in\Theta^{-1}(\HH_m)$ and $N\ge1$. Let $\gamma^N$ be the restriction of $\gamma$ to the indices with $n<N$, and put
$\xi_N=(h,s)-\sum_{n<N}\gamma_{jan}2^ng_{jan}\in\HH\oplus V$. By~\eqref{eq:gammavec}, $\Theta(h,s,\gamma^N)=[B,\iota]\xi_N$, so
$\Lambda_m\xi_N=-(1-P_m)\sum_{n\ge N}\gamma_{jan}2^nT^a\omega_{jn}$, and~\eqref{eq:R2} gives $\|\Lambda_m\xi_N\|\le C2^{-N}t_N^{-1/2}\|\gamma\|$, where $C$ depends only on $q$ and $r$.
Hence $\|G_{m,t_N}\xi_N\|\le C2^{-N}\|\gamma\|$. By~\eqref{eq:R1},
\[
\|(Q_m-G_{m,t_N})\xi_N\|\le\|(Q_m-G_{m,t_N})(h,s)\|+\sum_{n<N}|\gamma_{jan}|2^n4^{-N}\longrightarrow0\qquad(N\to\infty),
\]
so $Q_m\xi_N\to0$. Since $\Lambda_mQ_m=\Lambda_m$, we have $[B,\iota](\xi_N-Q_m\xi_N)\in\HH_m$, that is,
$\bigl((h,s)-Q_m\xi_N,\gamma^N\bigr)\in\mathcal E_m$. These elements converge to $(h,s,\gamma)$.

\emph{Step 5: the quotients.} Let $(h,s,\gamma)\in\mathcal E_m$. Subtracting the finite combination $\sum\gamma_{jan}\Gamma_{jan}$ of elements of $\ker\Theta$, we obtain $(h',s',0)$ with the same image $Bh'+\iota(s')\in\HH_m$. By~\eqref{eq:Gen}, $s'\in V_m$, so $\iota(s')\in\HH_m$ and, by~\eqref{eq:TinvH},
$h'\in\HH_m$. Hence $\Theta(\mathcal E_m)\subseteq B\HH_m+\iota(V_m)$, and Step~4 gives
\[
\mathcal Y_m=\Theta(\Theta^{-1}(\HH_m))=\mathcal X_m+\iota(V_m),
\]
since the right side is closed in $\Rr$. For $m=0$ we get $s'=0$ and $h'=0$; so $\ker\Theta$ is the closed span of the $\Gamma_{jan}$.

For $s\in V_m$ we have $\iota(s)\in\mathcal X_m$ if and only if $s\in N_m$. If $m_j=m$, then $\|\iota(w_j)-Bh_{jn}\|_{\Rr}=\|\omega_{jn}\|_{\Rr}\le2^{-n}$, so $\iota(w_j)\in\mathcal X_m$, and these $w_j$ span $N_m$. Conversely, let $d_l=m$. By~\eqref{eq:R2} and the definition of $\sigma_{jal}$,
$(f_l,b_l)\perp g_{jan}$ for all $j,a,n$, so $(f_l,b_l,0)\perp\ker\Theta$, and $\Theta(h,s,\gamma)\mapsto\ip h{f_l}+\ip s{b_l}$ is a well-defined bounded functional on $\Rr$. It vanishes on $B\HH_m$ because $f_l\perp\HH_m$, hence on $\mathcal X_m$. So $\iota(s)\in\mathcal X_m$ with
$s\in V_m$ implies $s\perp b_l$ for all $l$ with $d_l=m$, that is, $s\in N_m$.

Hence $\iota$ induces isomorphisms $F(m)\cong V_m/N_m\to\mathcal Y_m/\mathcal X_m$, natural in $m$. They are module maps, since $T\iota(s)=\iota(zs)+Bu(s)$ and $Bu(s)\in B\HH_m$ for $s\in V_m$.
\end{proof}

The numbers $t_n$ in Step~3, and hence the rate of convergence in~\eqref{eq:R2}, depend on the vectors chosen before. With rates fixed in advance the density in Step~4 can fail; an example is given in \cite[Remark~9.9]{Tom26}.

\section{Several eigenvalues and connected spectrum}\label{sec:several}

\begin{theorem}\label{thm:several}
Let $M$, $\Sigma$, $T$ and $\HH_m$, $m\in M$, be as in Theorem~\ref{thm:base}, and let $F:M\to\Mod$ be a functor with $F(0)=0$ such that all eigenvalues of $z$ on the modules $F(m)$ belong to $\Sigma$. There is a separable Hilbert space $\Rr\subseteq\HH$, continuously included, with $T\Rr\subseteq\Rr$ such that $T|_{\Rr}$ is bounded and the following
holds.
\begin{enumerate}[label=(\alph*)]
\item There is an isomorphism $(m,U)\mapsto\mathcal L(m,U)$ of $L(F)$ onto $\Lat(T|_{\Rr})$ such that $\mathcal L(m,U)$ has the closure $\HH_m$ in $\HH$.
\item If $U\subseteq U'$ are submodules of $F(m)$, then $\mathcal L(m,U')/\mathcal L(m,U)\cong U'/U$ as $\C[z]$-modules, where $z$ acts on the left side as $T$. If $\mathcal L\subset\mathcal L'$ in $\Lat(T|_{\Rr})$ have different closures in $\HH$, then $\dim\mathcal L'/\mathcal L=\infty$, and the operator induced by $T$ on $\mathcal L'/\mathcal L$ has the spectrum $\Sigma$.
\item There is a polynomial $Q\ne0$ whose zeros belong to $\Sigma$ such that $Q(T)$ is a bounded operator from $\HH$ to $\Rr$ and $Q(T)\HH_m\subseteq\mathcal L(m,0)$ for all $m\in M$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\lambda_1,\dots,\lambda_s$ be the eigenvalues of $z$ on the modules $F(m)$. If $s=0$, then $F=0$, and $\Rr=\HH$, $Q=1$, $\mathcal L(m,0)=\HH_m$ satisfy (a), (c) and, since all gaps of $\Lat T$ are infinite-dimensional, all of (b) except the statement on the spectrum, which is proved below. Let $s\ge1$. For a module $F(m)$ let $F_i(m)$ be its $\lambda_i$-primary part, the kernel of $(z-\lambda_i)^r$, where $r\ge1$ is chosen so large that this holds for all $m$ and $i$. Then
$F=\bigoplus_iF_i$ as functors. By~\eqref{eq:gp} the operator $T-\lambda_i$ is in general position; its lattice is that of $T$. So Theorem~\ref{thm:functor}, applied to $T-\lambda_i$ and to $F_i$ with $z-\lambda_i$ in place of $z$, gives $\Rr_i\subseteq\HH$ with $(T-\lambda_i)^r\HH\subseteq\Rr_i$ and $T\Rr_i\subseteq\Rr_i$ such that with
\[
\mathcal X_{i,m}=\text{closure of }(T-\lambda_i)^r\HH_m\text{ in }\Rr_i,\qquad\mathcal Y_{i,m}=\Rr_i\cap\HH_m
\]
there are isomorphisms $\mathcal Y_{i,m}/\mathcal X_{i,m}\cong F_i(m)$ of $\C[z]$-modules, natural in $m$. Let $\Rr=\bigcap_i\Rr_i$ with $\|x\|_{\Rr}^2=\sum_i\|x\|_{\Rr_i}^2$. This is a Hilbert space, isometric to a closed subspace of $\bigoplus_i\Rr_i$, hence separable, and $T\Rr\subseteq\Rr$. Let $Q(z)=\prod_i(z-\lambda_i)^r$. Then
$Q(T)\HH\subseteq\Rr$. By the closed graph theorem $T$ is bounded on $\Rr$ and on $\Rr_i$, and $Q(T):\HH\to\Rr$ and $(T-\lambda_i)^r:\HH\to\Rr_i$ are bounded. Let $\mathcal X_m$ be the closure of $Q(T)\HH_m$ in $\Rr$ and $\mathcal Y_m=\Rr\cap\HH_m$. We claim that
\[
\mathcal Y_m\to\bigoplus_i\mathcal Y_{i,m}/\mathcal X_{i,m},\qquad y\mapsto(y+\mathcal X_{i,m})_i,
\]
is onto and has the kernel $\mathcal X_m$. Choose polynomials $e_i$ with $e_i\equiv1\pmod{(z-\lambda_i)^r}$ and $e_i=g_i\prod_{j\ne i}(z-\lambda_j)^r$. Then $e_i(T)\HH_m\subseteq(T-\lambda_j)^r\HH_m\subseteq\mathcal X_{j,m}$ for $j\ne i$, and $e_i(T):\HH\to\Rr_j$ is bounded for $j\ne i$.

\emph{Onto.} Let $y_i\in\mathcal Y_{i,m}$ and $y=\sum_ie_i(T)y_i$. Then $e_i(T)y_i$ belongs to $\mathcal Y_{i,m}$ and to all $\mathcal X_{j,m}$ with $j\ne i$, and $e_i(T)y_i-y_i\in(T-\lambda_i)^r\HH_m\subseteq\mathcal X_{i,m}$. So $y\in\mathcal Y_m$, and $y$ is mapped to $(y_i+\mathcal X_{i,m})_i$.

\emph{Kernel.} Since $Q(T)\HH_m\subseteq(T-\lambda_i)^r\HH_m\subseteq\mathcal X_{i,m}$ for all $i$, $\mathcal X_m$ is contained in the kernel. Let $y$ be in the kernel. As $Q$ divides $\sum_ie_i-1$, $y-\sum_ie_i(T)y\in Q(T)\HH_m$. For fixed $i$ there are $h_n\in\HH_m$ with $(T-\lambda_i)^rh_n\to y$ in $\Rr_i$, hence also in $\HH$. Then
$e_i(T)(T-\lambda_i)^rh_n=Q(T)g_i(T)h_n\in Q(T)\HH_m$ converges to $e_i(T)y$ in $\Rr_i$, because $T$ is bounded on $\Rr_i$, and in $\Rr_j$ for $j\ne i$, because $e_i(T):\HH\to\Rr_j$ is bounded. So it converges in $\Rr$, and $e_i(T)y\in\mathcal X_m$. Hence $y\in\mathcal X_m$, and the claim is proved.

So $\mathcal Y_m/\mathcal X_m\cong F(m)$ as $\C[z]$-modules, naturally in $m$. For a submodule $U$ of $F(m)$ let $\mathcal L(m,U)$ be the inverse image of $U$ in $\mathcal Y_m$; it is closed, since $\mathcal Y_m$ and $\mathcal X_m$ are closed in $\Rr$ and $F(m)$ is finite-dimensional. Conversely, let $\mathcal L\in\Lat(T|_{\Rr})$. Its closure in $\HH$
belongs to $\Lat T$, so it is $\HH_m$ for some $m$. If $x\in\HH_m$ and $x_n\in\mathcal L$ converge to $x$ in $\HH$, then $Q(T)x_n\in\mathcal L$ converges to $Q(T)x$ in $\Rr$. So $\mathcal X_m\subseteq\mathcal L\subseteq\mathcal Y_m$, and $\mathcal L=\mathcal L(m,U)$ with $U=\mathcal L/\mathcal X_m$. The closure of $\mathcal L(m,U)$ in $\HH$ is $\HH_m$, because
$Q(T)\HH_m$ is dense in $\HH_m$ by~\eqref{eq:TinvH} for the operators $T-\lambda_i$. If $\mathcal L(m,U)\subseteq\mathcal L(m',U')$, then $m\le m'$; and for $m\le m'$ this inclusion holds if and only if $F(m\to m')U\subseteq U'$, by naturality. This proves (a), (c) and the first part of (b). If $\mathcal L\subset\mathcal L'$ have the closures $\HH_m\ne\HH_{m'}$ in $\HH$ and $\mathcal L'=\mathcal L+G$ with
$\dim G<\infty$, then $\HH_{m'}=\HH_m+G$, which is impossible because the gaps of $\Lat T$ are infinite-dimensional.

\emph{Spectrum.} Let $\zeta\notin\Sigma$. We show that $(T-\zeta)\mathcal L=\mathcal L$ for all $\mathcal L\in\Lat(T|_{\Rr})$; since $T-\zeta$ is injective on $\HH$, it follows that the operators induced by $T-\zeta$ on the quotients $\mathcal L'/\mathcal L$ are invertible. By~\eqref{eq:res} $(T-\zeta)\HH_m=\HH_m$ for all $m\in M$. We have $Q(\zeta)\ne0$; let $g$ be the polynomial with
$Q(z)-Q(\zeta)=(z-\zeta)g(z)$. If $y\in\Rr$ and $x=(T-\zeta)^{-1}y$, then $Q(\zeta)x=Q(T)x-g(T)y\in\Rr$. So $(T-\zeta)\Rr=\Rr$, and $(T-\zeta)^{-1}$ is bounded on $\Rr$ and leaves $\mathcal Y_m=\Rr\cap\HH_m$ invariant. It maps $Q(T)\HH_m$ into itself and therefore leaves $\mathcal X_m$ invariant. Hence $T-\zeta$ acts on the finite-dimensional space
$\mathcal Y_m/\mathcal X_m$ as an invertible operator, and it maps each of its invariant subspaces onto itself. This gives the claim.

Now let $\zeta\in\Sigma$ and let $\mathcal L\subset\mathcal L'$ have the closures $\HH_m\subset\HH_{m'}$, $m<m'$. Suppose that $T-\zeta$ induces a surjective operator on $\mathcal L'/\mathcal L$, that is, $\mathcal L'=(T-\zeta)\mathcal L'+\mathcal L$. Then $\mathcal L'=(T-\zeta)^n\mathcal L'+\mathcal L$ for all $n$. Write $Q=(z-\zeta)^qQ_1$ with $q\ge0$ and $Q_1(\zeta)\ne0$. Then
\[
(T-\zeta)^qQ_1(T)\HH_{m'}=Q(T)\HH_{m'}\subseteq\mathcal L'\subseteq(T-\zeta)^{q+1}\HH_{m'}+\HH_m .
\]
By~\eqref{eq:TinvH} for $T-\zeta$ we have $(T-\zeta)^{-1}\HH_m=\HH_m$. So $Q_1(T)\HH_{m'}\subseteq(T-\zeta)\HH_{m'}+\HH_m$, and since $Q_1$ and $z-\zeta$ are coprime, $\HH_{m'}\subseteq(T-\zeta)\HH+\HH_m$. This contradicts~\eqref{eq:gp}, as $m'\not\le m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmA}]
Necessity is Proposition~\ref{prop:nec}. Let $t$ be admissible and let all its finite labels belong to $\Sigma$. By Theorem~\ref{thm:structure} we may assume that $(L,t)=L(M;(k_\mu,\kappa_\mu)_{\mu\in\Lambda})$ with $\Lambda\subseteq\Sigma$. Theorem~\ref{thm:several} needs a functor that vanishes at the least element. Therefore let $\hat M=\{\hat0\}\cup M$ with a new least element $\hat0$, and put $k_\mu(\hat0)=0$ and $\kappa_\mu(\hat0,m)=0$ for $m\in M$. These are gap data on $\hat M$. Let
$F:\hat M\to\Mod$ be the functor~\eqref{eq:F}. Then $F(\hat0)=0$, and by~\eqref{eq:LF} $L(F)$ is $(L,t)$ with a new least element $(\hat0,0)$. Let $T$ be the operator of Theorem~\ref{thm:base} for $\hat M$, $\Sigma$ and $\HH'=0$, let $\Rr$ be as in Theorem~\ref{thm:several}, and let $\mathcal L_0=\mathcal L(0_M,0)$, where $0_M$ is the least element of $M$. The lattice of the operator $T_0$ induced by $T$ on
$\Rr/\mathcal L_0$ is the interval of $L(F)$ above $(0_M,0)$, that is, $L$. By Theorem~\ref{thm:several}(b) $\sigma(T_0)=\Sigma$, the cover $(m,U)\lessdot(m,U')$ has a one-dimensional gap, whose eigenvalue is the eigenvalue of $z$ on $U'/U$, and all other gaps are infinite-dimensional. So $\LatL T_0\cong(L,t)$. The space $\Rr/\mathcal L_0$ is separable and infinite-dimensional, since $M$ has at least
two elements.
\end{proof}

\begin{remark}\label{rem:gapspec}
In the operators constructed here the compression to every infinite-dimensional gap has the spectrum $\Sigma$, by Theorem~\ref{thm:several}(b). In general, let $\Lat T$ be finite and consider the compressions of $T$ to the gaps of a maximal chain. Since $T$ is block triangular with respect to these gaps, $\sigma(T)$ is contained in the union of the spectra of these compressions, and by~\eqref{eq:res} it contains each of these spectra. They are connected, since a nontrivial Riesz projection of a compression would give a nontrivial closed invariant subspace; see also Question~\ref{q:gapspec}.
\end{remark}

\section{Arbitrary spectrum}\label{sec:spec}

\begin{proof}[Proof of Theorem~\ref{thmB}, necessity]
Let $T$ be a bounded operator with $\sigma(T)=\Sigma$ and $\LatL T\cong(L,t)$. By~\eqref{eq:res} every $N\in\Lat T$ is invariant under the resolvent of $T$ and hence under its Riesz projections. If $\Sigma$ is the union of disjoint nonempty closed sets $\Sigma',\Sigma''$ with Riesz projections $P',P''$, then $N=P'N\dotplus P''N$. So $\Lat T$ is isomorphic to the product of the lattices of the
restrictions of $T$ to $\ran P'$ and $\ran P''$, and both factors have at least two elements. By induction, a partition of $\Sigma$ into $k$ nonempty open and closed subsets gives a product of $k$ lattices with at least two elements, and $2^k\le|L|$. Hence $\Sigma$ has finitely many components $\Sigma_1,\dots,\Sigma_c$, they are open in $\Sigma$, $T$ is the direct (in general not orthogonal) sum of operators $T_1,\dots,T_c$ with $\sigma(T_i)=\Sigma_i$, and
$\Lat T\cong\prod_i\Lat T_i$. If $N\subset N'$ in $\Lat T$ differ only in the $i$-th component, then $N'/N\cong N'_i/N_i$ as modules over $\C[z]$. So $\LatL T\cong\prod_i\LatL T_i$. If the space of $T_i$ is infinite-dimensional, then (a) holds for $\LatL T_i$ by Proposition~\ref{prop:nec}, and the space is separable. If it has the finite dimension $n\ge1$, then $\Sigma_i$ is
finite and connected, so $\Sigma_i=\{\omega_i\}$. The kernel of $T_i-\omega_i$ is one-dimensional, since otherwise its lines would be infinitely many invariant subspaces. So $T_i$ is a Jordan block, and $\LatL T_i$ is a chain with $n+1$ elements whose covers are $\omega_i$-covers. This is (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmB}, sufficiency]
We use induction on $c$. For $c=1$ take the operator of Theorem~\ref{thmA} in case (a) and a Jordan block in case (b). Let $c\ge2$. Choose $z_0\in\C$ and $a\in\Sigma$ with $|a-z_0|=\max_{z\in\Sigma}|z-z_0|>0$; after renumbering the components we may assume that $a\in\Sigma_c$. By induction there is an operator $T'$ on a separable space $\HH'$ with
$\sigma(T')=\Sigma_1\cup\dots\cup\Sigma_{c-1}$ and $\LatL T'\cong\prod_{i<c}(L_i,t_i)$. We construct an operator $S$ on a separable space with $\sigma(S)=\Sigma_c$ and $\LatL S\cong(L_c,t_c)$ such that
\begin{equation}\label{eq:prodlat}
\Lat(T'\oplus S)=\{N'\oplus K:N'\in\Lat T',\ K\in\Lat S\}.
\end{equation}
Then $T'\oplus S$ has the spectrum $\Sigma$ and the labelled lattice $\prod_{i\le c}(L_i,t_i)$.

\emph{Case (b) for $i=c$.} Let $n+1$ be the number of elements of $L_c$, let $S$ be the Jordan block of size $n$ with eigenvalue $\omega_c$, and let $Q(z)=(z-\omega_c)^n$; so $Q(S)=0$. Let $\mathcal M\in\Lat(T'\oplus S)$ and let $N'$ be the closure of the set of the first components of the elements of $\mathcal M$; so $N'\in\Lat T'$. If $(x,y)\in\mathcal M$, then $(Q(T')x,0)\in\mathcal M$. Since $\omega_c\notin\sigma(T')$, we have $Q(T')N'=N'$ by~\eqref{eq:res}, and
$Q(T')$ is invertible; so the vectors $Q(T')x$ with $(x,y)\in\mathcal M$ are dense in $N'$. Hence $N'\oplus0\subseteq\mathcal M$, and $\mathcal M=N'\oplus\{y:(0,y)\in\mathcal M\}$.

\emph{Case (a) for $i=c$.} We proceed as in the proof of Theorem~\ref{thmA}, with $(L_c,t_c)$ and $\Sigma_c$ in place of $(L,t)$ and $\Sigma$, but we apply Theorem~\ref{thm:base} with the given $T'$, $z_0$ and $a$. We obtain $T$ on $\HH$ with $\sigma(T)=\Sigma_c$ and $\Lat T=\{\HH_m:m\in\hat M\}$, a space $\Rr$ and $\mathcal L_0$ such that the operator $S$ induced by $T$ on $\Rr/\mathcal L_0$ satisfies
$\sigma(S)=\Sigma_c$ and $\LatL S\cong(L_c,t_c)$. Let $Q$ be as in Theorem~\ref{thm:several}(c). The elements of $\Lat(T'\oplus S)$ correspond to the closed subspaces $\mathcal M$ of $\HH'\oplus\Rr$ that are invariant under $T'\oplus T|_{\Rr}$ and contain $0\oplus\mathcal L_0$. Let $\mathcal M$ be one of them. By~\eqref{eq:split-sum} its closure in $\HH'\oplus\HH$ is $N'\oplus\HH_m$ with $N'\in\Lat T'$ and
$m\in\hat M$. The set of the first components of the elements of $\mathcal M$ is dense in $N'$.

Let $y\in\HH_m$. There are $(x_n,y_n)\in\mathcal M$ that converge to $(0,y)$ in $\HH'\oplus\HH$. Then $(Q(T')x_n,Q(T)y_n)\in\mathcal M$ converges to $(0,Q(T)y)$ in $\HH'\oplus\Rr$, since $Q(T):\HH\to\Rr$ is bounded. Hence $0\oplus Q(T)\HH_m\subseteq\mathcal M$. If $(x,y)\in\mathcal M$, then $y\in\HH_m$, so
$(Q(T')x,0)=(Q(T')x,Q(T)y)-(0,Q(T)y)\in\mathcal M$. The zeros of $Q$ belong to $\Sigma_c$ and not to $\sigma(T')$. So $Q(T')N'=N'$ by~\eqref{eq:res}, and the vectors $Q(T')x$ with $(x,y)\in\mathcal M$ are dense in $N'$. Hence $N'\oplus0\subseteq\mathcal M$, and $\mathcal M=N'\oplus\{y:(0,y)\in\mathcal M\}$. This is~\eqref{eq:prodlat}.
\end{proof}

The choice of the component that contains $a$ matters when one component of $\Sigma$ lies in a bounded component of the complement of another one, for example, for a circle and its centre. Then, by the maximum principle, not all Riesz projections are norm limits of polynomials in the operator, and~\eqref{eq:prodlat} is not a formal consequence of $\sigma(T')\cap\sigma(S)=\emptyset$. For example, let $S$ be the multiplication by $z$ on $L^2$ of the unit circle, let $T'=0$ on $\C$, and let $H^2\subset L^2$ be the Hardy space. The spectra are disjoint, but $\{(f(0),f):f\in H^2\}$ is a closed invariant subspace of $T'\oplus S$ that is not of the form $N'\oplus K$. (Here $\Lat S$ is infinite; for finite lattices see Question~\ref{q:split}.)

\section{Questions}\label{sec:open}

\begin{question}\label{q:gapspec}
Let $\Lat T$ be finite. The compression of $T$ to an infinite-dimensional gap has no nontrivial closed invariant subspace, so its spectrum is connected. Which assignments of compact connected sets to the $\infty$-covers of a finite lattice occur? For a chain with three elements and two infinite-dimensional gaps the two spectra must intersect, since otherwise $T$ is similar to the direct sum of the two compressions \cite{Ros56} and $\Lat T$ is not a chain. Is this condition sufficient?
\end{question}

\begin{question}
Let $\Sigma$ be contained in the closed unit disc. For which labelled lattices $(L,t)$ can the operator in Theorem~\ref{thmA} be chosen as a contraction? For the lattice with two elements this is possible if and only if $\Sigma$ does not contain the unit circle \cite[Theorem~1.1]{NK26}; the necessity of this condition is a theorem of Brown, Chevreau and Pearcy, see \cite{NK26}.
\end{question}

\begin{question}
What are the analogues of Theorems~\ref{thmA} and~\ref{thmB} on $\ell^p$, $1\le p<\infty$, $p\ne2$, and on $c_0$? All finite lattices with at least two elements occur there with infinite-dimensional gaps \cite{LG26b}. The construction in Section~\ref{sec:ranges} uses orthogonal complements.
\end{question}

\begin{question}
Which labelled lattices occur for operators with infinitely many invariant subspaces? The ideal lattices of countable join-semilattices with a least element and at least two elements occur with infinite-dimensional gaps \cite{LG26b}, and for quasinilpotent operators and the lattices $\cO(P)$ of countable posets $P$ all possible labellings are described in \cite[Theorem~C]{Tom26}.
\end{question}

\begin{question}\label{q:split}
Let $\Lat T'$ and $\Lat S$ be finite and $\sigma(T')\cap\sigma(S)=\emptyset$. Does every closed invariant subspace of $T'\oplus S$ have the form $N'\oplus K$ with $N'\in\Lat T'$ and $K\in\Lat S$? This is true if one of the two operators acts on a finite-dimensional space, by the argument in case~(b) of the proof of Theorem~\ref{thmB} with the minimal polynomial of this operator in place of $Q$. It is also true if the
polynomially convex hulls of the two spectra are disjoint, because then the projections onto the two summands are norm limits of polynomials in $T'\oplus S$.
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}